\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[letterpaper,textwidth=6.09in,textheight=8.86in,
  centering,headheight=14pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  pdftitle={Tensor products, symmetric squares, and matroid representability},
  pdfauthor={Kevin Cui},
  pdfsubject={Matroid products, division rings, and symmetric powers},
  pdfkeywords={matroids, tensor products, symmetric powers, graphic matroids, division rings},
  pdflang={en-US},pdfdisplaydoctitle=true}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arref}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\doiref}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\cl}{\operatorname{cl}}

\newcommand{\cC}{\mathcal C}
\newcommand{\TT}{\mathcal T}

\newcommand{\FF}{\mathbb F}
\newcommand{\mR}{\mathsf{NP}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\tref}[1]{Theorem~\ref{#1}}
\numberwithin{equation}{section}
\title[Tensor products and symmetric squares]{Tensor products, symmetric squares,\\ and matroid representability}
\author{Kevin Cui}
\date{December 28, 2026}
\subjclass[2020]{Primary 05B35. Secondary 05C50, 16K40}
\keywords{Matroid representation, tensor product, symmetric power, graphic matroid, division ring, non-Pappus matroid}

\begin{document}
\raggedbottom
\begin{abstract}
A finite matroid is representable over a field if and only if one
can start with it and take arbitrarily many successive symmetric
squares. Equivalently, some tensor product with the cycle matroid
of the diamond graph has symmetric powers of all degrees.
For connected matroids, representability over a division ring is
equivalent to admitting a tensor product with the cycle matroid of
every complete graph. Square grids suffice. For a fixed simple
coloopless matroid, we give grids of side $O(s)$ such that each product
contains a product with the cycle matroid of $K_{s+1}$ as a minor.
We prove a relative form of the test in any minor-closed class
and classify the classes containing a triangle
in which every pair admits a tensor product in the class. Matroids
with tensor powers of all degrees form a strict intermediate class
between field and division-ring representability. The non-Pappus
matroid has all tensor powers but no symmetric square. The minimum
size for this separation is eight. Every field-representable
matroid occurs as a minor of excluded minors for symmetric squares with
connectivity within a fixed additive constant of their rank.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Can the existence of tensor products detect whether a matroid is
representable? An answer has to account for two
features of the problem. A pair of matroids may admit several tensor
products with different dependencies. Moreover, a projective geometry
recovered from incidence axioms can have a noncommutative coordinate
division ring.

Write $\TT(M,N)$ for the set of matroids $P$ on $E(M)\times E(N)$ such
that
\begin{equation}\label{eq:box}
              r_P(X\times Y)=r_M(X)r_N(Y)
      \quad (X\subseteq E(M),\ Y\subseteq E(N)).
\end{equation}
These are the \emph{tensor products} of $M$ and $N$ in the sense
of Las Vergnas \cite{LV}. For more factors use the same rule on
all boxes. Repeating a factor gives a \emph{tensor power}. Recall
also that a symmetric square of a
loopless rank-$r$ matroid on $E$ is a rank-$\binom{r+1}{2}$ matroid
on unordered pairs with repetition, in which multiplying all labels
by any fixed label gives a copy of the original matroid. Let
$G_s=M(K_{s+1})$ be the rank-$s$ cycle matroid of the complete graph.
Thus $G_2$ is the three-point line $\Delta=U_{2,3}$. A field in this
paper is commutative. Representations over division rings use columns
in right vector spaces.

\begin{mainthm}[Graphic tests]\label{thm:tests}
Let $M$ be a finite connected matroid.
\begin{enumerate}
\item[\rm (i)] $M$ is representable over a division ring if and only if
$\TT(M,G_s)$ is nonempty for every $s\ge1$.
\item[\rm (ii)] $M$ is representable over a field if and only if for
every $s\ge1$ some $P\in\TT(M,G_s)$ admits a second symmetric power.
\end{enumerate}
\end{mainthm}

Products for different $s$ may be chosen independently. In both
tests it is enough to use any unbounded sequence of $s$, by restriction.
One may also replace the complete graphs by all graphs. Indeed the
usual signed incidence columns of a graph have entries in the prime
field of every division ring.

B\'erczi, Geh\'er, Imolay, Lov\'asz, Padr\'o and Schwarcz
\cite[Theorems~1.1 and 1.2]{BGL} characterized representability over
division rings using iterated tensor products with $\Delta$. In their
criterion for a prescribed characteristic the testing matroids can be
fixed in advance. With unrestricted characteristic their iteration
allows intermediate choices depending on $M$. They asked whether a
single prescribed sequence of tests works for all connected $M$
\cite[Remark~5.12 and Section~8, Question~2]{BGL}.
Part~{\rm(i)} answers this question with graphic matroids.

For a division ring $D$ let $\Rep(D)$ denote the class of finite
matroids representable over $D$. Classes are closed under isomorphism.
We prove the following relative form of the graphic test.

\begin{mainthm}[Tests in a class]\label{thm:relative}
Let $\cC$ be a minor-closed class of finite matroids and let $M$ be
connected of rank at least two. The following are equivalent.
\begin{enumerate}
\item[\rm (i)] For every $s\ge1$, some member of $\TT(M,G_s)$ lies in $\cC$.
\item[\rm (ii)] There exists an at most countable division ring $D$ with
$\displaystyle M\in\Rep(D)\subseteq\cC$.
\end{enumerate}
\end{mainthm}

For example, if one forbids a $U_{2,\ell+2}$ minor in the products,
the test recognizes representability over some finite field of order
at most $\ell$. To distinguish fields from general division rings it
suffices to forbid the non-Pappus matroid.

The complete graphs can even be replaced by square grids, or
by any family of finite simple graphs of unbounded treewidth.
The key point is a minor construction inside \emph{every} product
with a grid (\tref{thm:grid}). For fixed simple coloopless $M$,
a grid of side linear in $s$ suffices to recover a product with
$G_s$. We also obtain finite graph certificates for implications
between representation problems over division rings
(\tref{thm:imply}).

\begin{mainthm}[Separation of powers]\label{thm:separate}
The rank-three non-Pappus matroid $\mR$ on nine points has the
following properties.
\begin{enumerate}
\item[\rm (i)] Every noncommutative division ring represents $\mR$.
\item[\rm (ii)] $\mR$ has tensor powers of every positive degree.
They can be chosen compatibly under regrouping and invariant under
all permutations of the factors.
\item[\rm (iii)] $\mR$ has no symmetric power of any degree $d\ge2$.
\end{enumerate}
\end{mainthm}

Anderson \cite[Question~2.27]{Anderson} asked whether a matroid can have a tensor
power and no symmetric power of the same degree, or conversely.
\tref{thm:separate} answers this in degree two, with tensor powers
in all degrees. Rank three is best possible. Among all ranks
the minimum size is eight. Indeed, on at most eight elements having
a symmetric square is equivalent to field representability
(\tref{thm:eight}).

Excluded minors for symmetric squares can have
arbitrarily high connectivity. For every $t\ge1$ we give such a
matroid of rank $4t$ on $8t$ elements, with connectivity $2t+1$
and with all proper minors representable over every infinite field
(\tref{thm:excluded}). The obstruction is a closure property of
the sets whose contraction makes two fixed spanning sides skew
(\tref{thm:split}). Applying it to the construction of Mayhew,
Newman and Whittle \cite{MNW} gives a second result. Every
field-representable matroid occurs as a minor of excluded minors
whose connectivity is within a constant of their rank
(\tref{thm:cofinal}).

The class of matroids
admitting a second symmetric power is minor-closed. By
\tref{thm:separate} it cannot contain $\Rep(D)$ for a noncommutative
$D$. Applying \tref{thm:relative} gives the hard implication in
\tref{thm:tests}{\rm(ii)}. The same proof works for the class excluding $\mR$ as a minor.

There is also a test with a single fixed factor. Let $F=M(K_4-e)$ be the cycle matroid of the
diamond graph, two triangles sharing an edge. It has rank three
and five elements.

\begin{samepage}
\begin{mainthm}[Field representability]\label{thm:fan}
For a finite matroid $M$ the following are equivalent.
\begin{enumerate}
\item[\rm (i)] $M$ is representable over a field.
\item[\rm (ii)] Starting with $M$ one can take arbitrarily many
successive symmetric squares.
\item[\rm (iii)] In arbitrarily large degrees some tensor power of
$M$ admits a symmetric square.
\item[\rm (iv)] Some fixed $P\in\TT(M,F)$ has symmetric powers
of every positive degree.
\end{enumerate}
\end{mainthm}
\end{samepage}

In (ii) each step takes a square of the entire preceding matroid.
This differs from taking symmetric powers of the starting matroid
in increasing degrees. In (iv) the five-element factor $F$ is
universal and the product $P$ is chosen once. For loopless inputs
the condition on $P$ is equivalent to its tropical linear space
being the variety of a tropical ideal.

Theorem~\ref{thm:separate} shows why tensor powers alone
cannot replace symmetric powers in the tropical criterion
\cite[Theorem~1.4]{Anderson}. Earlier, Draisma and Rinc\'on
\cite{DR} used a tensor obstruction to rule out tropical realizability
of a direct sum involving the V\'amos matroid. Other recent work
on symmetric powers addresses rank and multilinearity \cite{JT},
the V\'amos matroid itself \cite{Nak} and the nonexistence of
greatest elements in the weak order \cite{HWW}.

The theorem includes disconnected inputs. To deduce (i) from (iv),
we place symmetric squares of products of the individual
components with $\Delta$ in one connected matroid. This forces
all the component representations to have the same characteristic.

Sections~\ref{sec:graph} and~\ref{sec:geometry} prove
\tref{thm:relative} by contracting corresponding sets in blocks of
a complete graph. Section~\ref{sec:grid} proves the grid theorem
and the finite implication criterion. Section~\ref{sec:sym} proves \tref{thm:separate}
and completes \tref{thm:tests}. Section~\ref{sec:rank} proves the rank obstruction and constructs
the excluded minors. Along the way we obtain rank formulas in
symmetric powers without assuming linearity. In particular, seven
union ranks determine the rank of a product of three sets
(Proposition~\ref{prop:three}). Section~\ref{sec:eight} determines
the minimum size of a separation. Sections~\ref{sec:classes}
and~\ref{sec:tower} classify minor-closed classes admitting tensor
products and turn this classification into tests using iterated
squares. In particular, matroids admitting tensor powers of all
degrees form a strict intermediate class between field and
division-ring representability, even in rank three. Finally
Section~\ref{sec:book} treats the diamond.

\section{Products with complete graphs}\label{sec:graph}

We use standard matroid terminology \cite{Oxley}. All matroids are
finite until the incidence construction in Section~\ref{sec:geometry}.
Two disjoint sets are \emph{skew} if the rank of their union is the
sum of their ranks. In that case their restrictions form a direct
sum and contracting one preserves the restriction to the other.
The analogous convention applies to more than two sets.

\subsection{Two facts about products}

A fibre over a nonloop is a labelled copy of the other factor.
A fibre over a loop consists of loops. If $J$ is independent in
$N$, the sets $E(M)\times\{j\}$ for $j\in J$ form a direct sum in
every $P\in\TT(M,N)$, by \eqref{eq:box}. Conversely, suppose the
nonloop fibres in both directions are copies of the respective
factors, the prescribed loops are loops and $r(P)=r(M)r(N)$.
Then \eqref{eq:box} holds. Indeed, a product of two bases spans by
successive use of the fibres, so it is a basis. Now take bases of
$X$ and $Y$ and extend them to bases of the factors. This is the
usual full-rank criterion for tensor products
\cite[Lemma~2.2]{Anderson}.

\begin{lemma}[Commuting coefficients]\label{lem:commute}
Let matrices $A_1,\ldots,A_d$ over a division ring $D$ have entries
in division subrings $D_1,\ldots,D_d$ that commute elementwise across
distinct indices. Their Kronecker product has the product of the
ranks on every box of columns. This remains true for any grouping
of the coordinates.
\end{lemma}

\begin{proof}
Restrict the columns of each $A_i$ to its side of the box. Invertible
row and column operations over $D_i$ reduce that matrix to an identity
block and zero entries. The Kronecker products of the change-of-basis
matrices act on the product by the corresponding operations and are
invertible, since coefficients from distinct factors commute. Counting
the remaining identity entries proves the assertion. The division
subrings generated by disjoint groups of factors still commute.
\end{proof}

\subsection{Minors and regrouping}

We recall two results of \cite[Lemmas~4.1, 4.7 and 4.9]{BGL} and
\cite[Lemma~2.3]{HLWW}. We include the arguments to make clear where
connectedness is needed.

\begin{lemma}\label{lem:operations}
\begin{enumerate}
\item[\rm (a)] For $P\in\TT(M,N)$ and minors $M',N'$ of the factors,
some minor of $P$ belongs to $\TT(M',N')$.
\item[\rm (b)] In a product of connected loopless factors the
restriction to a set of coordinates, with all other entries fixed,
is independent of the fixed entries. Any partition of the coordinates
gives a product of the corresponding restrictions.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), deletion is immediate. To contract $Z\subseteq E(M)$,
contract $Z\times E(N)$. If $Y\subseteq E(N)$, extend a basis of
$Y$ to one of $N$. The fibres on this last basis form a direct sum,
and together they give
\[
 r_P\big((Z\times E(N))\cup(X\times Y)\big)
 =r_M(Z)\big(r(N)-r_N(Y)\big)+r_M(Z\cup X)r_N(Y).
\]
Subtracting $r_M(Z)r(N)$ gives the required box rank. Repeat in
the other factor.

For (b), vary one fixed coordinate. Let $C$ be a circuit of that
factor and $X$ any set of tuples on the remaining coordinates.
Writing $X^i=X\times\{i\}$, we have for every $j\in C$
\[
                r_P(X\times C)=\sum_{i\in C\setminus\{j\}}r_P(X^i).
\]
Indeed the full slices over $C\setminus\{j\}$ form a direct sum
by the box ranks, and each tuple over $j$ is spanned by the other
points of its fibre on $C$. Comparing the sums gives equality of
the slice ranks along the circuit. Connectivity proves independence
of the fixed coordinate. For a partition into groups, a product
of bases of the group restrictions spans by successive substitutions.
It has the full rank by the original box formula. Extending bases
of subsets within the groups now gives all required box ranks.
\end{proof}

\subsection{Contracting in blocks of vertices}

Number the vertices of $K_{s+1}$ by a root $0$ and $s$ other vertices.
We call an edge incident with the root a \emph{star edge}. For a graph edge $e$ and a set $X\subseteq E(M)$, let $X^e$
denote $X\times\{e\}$. We abbreviate $\{x\}^e$ to $x^e$.

\begin{lemma}[Block contraction]\label{lem:compression}
Suppose $T\in\TT(M,G_{st})$ with $s,t\ge1$. Split the nonroot
vertices into $t$ blocks $V_i=\{1_i,\ldots,s_i\}$. Write $U_i$ for
the labels over the complete graph on $\{0\}\cup V_i$.
Identify all the $U_i$ by their subscripts.
\begin{enumerate}
\item[\rm (a)] The restrictions $T|U_i$ agree as labelled matroids.
\item[\rm (b)] Let $F\subseteq U_1$, and let $W\subseteq U_1\setminus F$
consist of labels over star edges. Put $H=((T|U_1)/F)|W$.
Then some member of $\TT(H,G_t)$ is a minor of $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
We may assume $t\ge2$. Write $r=r(M)$. The $U_i$ form a direct
sum of rank-$sr$ restrictions, since the star edges form a tree
and those in each block span that block. For $i\ne j$ set
\[
 D_{ij}=\{x^{a_i a_j}:x\in E(M),\ 1\le a\le s\}.
\]
These are all the labels over a matching. The matching together
with the star edges in block $i$ forms a tree on the two blocks and
the root. Thus $D_{ij}$ has rank $sr$, is skew to each of $U_i,U_j$
separately, and lies in the closure of their union.

In $T/D_{ij}$ corresponding labels of $U_i,U_j$ are parallel or
both loops. To see this, fix a nonloop $x$ of $M$. In its graph
fibre, contracting the matching identifies corresponding endpoints.
This argument uses a triangle for a star edge and a four-cycle for
an internal edge. Further contractions preserve parallelism or
turn both points into loops. As both restrictions retain all their
ranks, this proves~{\rm(a)}.

Let $F_i$ be the copy of $F$ in $U_i$, put $f=r_T(F)$ and contract
all the $F_i$ to obtain $T'$. Write $U'_i=U_i\setminus F_i$ and
$h=sr-f$. The $U'_i$ still form a direct sum, each of rank $h$.
The key equality is
\begin{equation}\label{eq:matching}
                 r_{T'}(D_{ij})=h.
\end{equation}
Indeed, parallelism after contracting $D_{ij}$ gives
\[
 r_T(D_{ij}\cup F_i\cup F_j)
     =r_T(D_{ij}\cup F_i)=sr+f.
\]
Subtracting $2f$ gives \eqref{eq:matching}. The other contractions
have no effect because $D_{ij}$ is spanned by $U_i\cup U_j$.
Moreover $D_{ij}\cup U'_i$ still spans $U'_j$, by the triangles
on corresponding star edges. It follows that $D_{ij}$ is skew to
each of $U'_i,U'_j$ separately.

Retain the copies of $W$ in the blocks. Over the graph edge $ij$
of the smaller complete graph retain $x^{a_i a_j}$ precisely for
the labels $x^{0a_1}\in W$. This edge carries a copy of $H$.
Indeed, contract $U'_j$ in $T'$. The remaining matching labels
become parallel to their counterparts in block $i$, or both are
loops, and neither restriction loses rank. This argument does not
require $W$ to span $U'_1$.

Finally fix a nonloop label of $H$. Its $t$ star copies are
independent. Before contraction the corresponding labels were the
edges of a complete subgraph in the $x$-fibre. All spanning relations
of this graph persist under contraction. Every spanning tree therefore
still spans the fibre, and the star copies give rank $t$. Hence every spanning tree
is a basis and every original cycle is dependent. For a loop of
$H$ all its copies are loops. The total rank is $t r(H)$ by the
direct sum on the stars and the triangle spans. The full-rank
criterion proves~{\rm(b)}.
\end{proof}

\begin{remark}\label{rem:distinction}
Part~{\rm(a)} is a correspondence between blocks of graph vertices.
They overlap at the root. The matching rank \eqref{eq:matching} in
part~{\rm(b)} lets us perform the same contraction in every block,
including contractions of labels over edges away from the root. We
use this freedom even when the contractions have no description as
minors taken separately in the two factors.
\end{remark}
\section{Completing a geometry inside a class}\label{sec:geometry}

Fix a minor-closed class $\cC$. Call $M$ \emph{admissible} in this
section if for every $s\ge1$ some member of $\TT(M,G_s)$ belongs
to $\cC$. Admissibility passes to restrictions, and an admissible
matroid belongs to $\cC$ by taking $s=1$.

For $A,B\subseteq E(M)$ write
\[
              \delta_M(A,B)=r_M(A)+r_M(B)-r_M(A\cup B).
\]
We say that an extension \emph{witnesses} $A,B$ if either
$\delta_M(A,B)=0$ or some nonloop lies in both closures.
Such a witness persists in every further extension. Only one
point is needed even when the rank overlap is large.

\begin{lemma}\label{lem:grow}
Suppose that $M$ is simple, connected, admissible and of rank $r\ge2$.
\begin{enumerate}
\item[\rm (a)] Every pair of subsets of $M$ has a witness in a
simple connected admissible extension of rank $r$, with at most
one additional point.
\item[\rm (b)] $M$ has a simple connected admissible extension of
rank $2r-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $T\in\TT(M,G_{2t})\cap\cC$. In the first block of two vertices
let $u,v$ be the star edges and $w$ the edge joining the other two
vertices. Write $E=E(M)$.

For~{\rm(a)} we use a restriction of the modular-extension minor
of \cite[Theorem~5.1]{BGL}. The corresponding common-information
theorem for polymatroids was proved by Padr\'o
\cite[Theorem~5.1]{Padro}. Assume $\delta_M(A,B)>0$. Extend a
basis of $B$ to one of $A\cup B$ by $J\subseteq A$. Then
$r(J)<r(A)$, so choose $x\in A-\cl(J)$. Apply
Lemma~\ref{lem:compression} with
\begin{equation}\label{eq:modular}
                 F=J^v\cup B^w,\qquad
                 W=E^u\cup\{x^v\}.
\end{equation}
The $v,w$ fibres are skew. Thus $F$ has rank $r(J)+r(B)$ and
$x^v$ is a nonloop modulo $F$. The union of $F$ and $E^u$ spans
$(J\cup B)^v$ by the triangles on $B$, so its rank is at least
$r+r(J\cup B)=r+r(F)$. This proves that $E^u$ survives unchanged.

Together with $F$, the set $B^u$ spans $B^v$ and hence $A^v$.
Likewise $A^u\cup F$ spans $J^w$, then $A^w$, and finally $A^v$.
Thus the new nonloop lies in the required intersection and in
the span of the connected restriction. Simplifying while keeping
$E^u$ preserves the witness, possibly as an old point.

For~{\rm(b)} fix $e\in E$ and take $F=\{e^w\}$ and
$W=E^u\cup E^v$. Both copies of $M$ survive unchanged, since the
$w$-fibre is skew to either of the others. Their union has rank
$2r-1$. The points $e^u,e^v$ are now parallel, so the union is
connected. Again simplify while preserving $E^u$.

In either case Lemma~\ref{lem:compression} supplies a product of
the resulting extension with $G_t$ in $\cC$, using restriction for
the simplification. The possible extensions have bounded labelled
ground set, independently of $t$. One fixed extension therefore
occurs for unbounded $t$, proving admissibility.
\end{proof}

The rank increase in part~{\rm(b)} is useful even for one input
of rank three. A modular plane alone need not be coordinatizable
over a division ring.

\begin{proof}[Proof of \tref{thm:relative}]
If $M\in\Rep(D)\subseteq\cC$, combine a matrix for $M$ with the
reduced incidence matrix of the complete graph. The latter represents
$G_s$ over the prime field. Lemma~\ref{lem:commute} proves~{\rm(i)}.

Conversely suppose $M$ is admissible. Start with its simplification,
which is connected and has the same rank. Iterate
Lemma~\ref{lem:grow}. At each stage increase the rank once and
then witness every pair of subsets of the preceding finite stage
in turn. Denote the resulting chain of simple connected matroids by
\[
                      L_0\subseteq L_1\subseteq\cdots
\]
where inclusion means labelled restriction. On the countable union
$E_\infty$ the rank of a finite subset is its rank in any stage
containing it. For finite $A$ put
$\cl(A)=\{x:r(A\cup\{x\})=r(A)\}$. Every pair of finite sets
eventually has a witness. We give the incidence argument to keep
track of the finite restrictions in $\cC$.

A line is the closure of a pair of distinct points. Two distinct
lines contained in the closure of a rank-three set meet, by the
witness for their two generating pairs. Every line has at least
three points. Indeed, for distinct $x,y$ choose a circuit $C$
containing them in a common stage. A witness for $\{x,y\}$ and
$C\setminus\{x,y\}$ has rank one and supplies a third point, as
neither $x$ nor $y$ lies in the closure of the remaining circuit
elements. These incidence properties give the projective-space
axioms, including the Veblen axiom.

For clarity, incidence span agrees with the closure just defined.
Closure contains all lines through pairs of its points by the
finite matroid axioms. Conversely, suppose $p\notin\cl(A)$ and
$x\in\cl(A\cup\{p\})\setminus(\cl(A)\cup\{p\})$.
A witness for $A,\{p,x\}$ gives a point of $\cl(A)$ on the line
$px$. Thus $x$ lies on a line joining $p$ to $\cl(A)$.
Induction on a basis of any finite set proves the claim.

The ranks tend to infinity. The Veblen--Young theorem in its
arbitrary-dimensional form
\cite[Proposition~2.10]{BGL} therefore identifies this point set
with the full projectivization of a right vector space over a
division ring $D$. A line shows that $D$ is at most countable.
The agreement of spans shows that $D$ represents the simplification
of $M$ and hence $M$ itself.

Every finite point restriction belongs to a finite stage and thus
to $\cC$. To include arbitrary multiplicities and loops, take a
finite list of vectors $v_i$ over $D$ and add two fresh independent
coordinate vectors $u_i,w_i$ per label. The points represented by
\[
                       u_i,\quad w_i,\quad v_i+u_i+w_i
\]
are all distinct, including when $v_i=0$. They form a finite
restriction of the geometry. Contracting all $u_i,w_i$ yields the
prescribed list. This proves $\Rep(D)\subseteq\cC$.
\end{proof}

\begin{corollary}\label{cor:bounded}
Let $M$ be connected of rank at least two and $\ell\ge2$ an integer.
There is a representation of $M$ over a finite field of size at most
$\ell$ if and only if for every $s$ some $P\in\TT(M,G_s)$ has no
$U_{2,\ell+2}$ minor.
\end{corollary}

\begin{proof}
Apply \tref{thm:relative} with the class excluding that minor.
The projective line over $D$ has $|D|+1$ points, so $|D|\le\ell$.
A finite division ring is a field by Wedderburn's theorem. Conversely
every simple rank-two minor over such a field has at most $\ell+1$
points.
\end{proof}

\begin{remark}\label{rem:exceptions}
The rank condition in \tref{thm:relative} is necessary. A single
point passes the tests in the class of graphic matroids. That class
cannot contain $\Rep(D)$ for any $D$, since $G_2$ has a representable
tensor square isomorphic to the nongraphic cographic matroid of
$K_{3,3}$ \cite[Lemma~7.14]{BGL}. For the unrestricted test in
\tref{thm:tests}{\rm(i)}, connected matroids of rank at most one
are representable over every field. Taking $\cC$ to be all finite
matroids proves that part of the theorem.
\end{remark}

\section{Square grids and representation implications}\label{sec:grid}

Let $Q_k$ be the cycle matroid of the $k$ by $k$ square grid, with
$k$ vertices on each side. Although $G_s$ is not a minor of a
planar graphic matroid for $s\ge4$, a minor relation holds after
taking tensor products.

\begin{theorem}[Grid products]\label{thm:grid}
Let $M$ be simple and coloopless, of positive rank $r$, on $m$
elements. For $s\ge2$ put $k=(2m+4)s+2$. Every member of
$\TT(M,Q_k)$ has a minor in $\TT(M,G_s)$.
\end{theorem}

The assertion concerns all products, including ones for which no
representation has been given. Colooplessness is essential, as a
one-element rank-one factor shows. For fixed $M$ admitting the
products, the order of growth in $s$ is best possible. Counting
elements gives $2k(k-1)\ge\binom{s+1}{2}$ for any such minor.

\begin{proof}
We describe a graph $H$ as a minor of the grid. Apply
Lemma~\ref{lem:operations}(a) to obtain $P\in\TT(M,M(H))$.
Write $X_e=X\times\{e\}$, $x_e=(x,e)$, and call
$\{x\}\times E(H)$ row $x$.

\smallskip\noindent
\emph{A local rank observation.}
For a vertex $b$, first contract all fibres over edges avoiding $b$.
The incident edges are nonloops in the graphic quotient. By the
contraction rule the rows indexed by any independent set of $M$
form a direct sum in the resulting product. Thus selecting at $b$
one incident edge for each of several independent labels gives
independent pairs even over all pairs avoiding $b$. The edges
chosen for different labels may coincide. If $x\notin\cl_M L$,
a single $x_e$ incident with $b$ is independent over the union
of all pairs avoiding $b$ and all $L$-rows. For this apply the
same argument to a basis of $L$ together with $x$.

\smallskip\noindent
\emph{The layout.}
Take $s$ tracks indexed by $1,\ldots,s$. Track $i$ starts at a
vertex $a_i$ on the left, proceeds to the right in row $i$ of an
array, and, for $i<s$, turns downwards in column $i$. It meets the other
tracks in increasing order of their indices. Add a root $o$ joined
to every $a_i$. For $i<j$ the meeting in column $i$ and row $j$
is replaced by a square with four distinct boundary vertices,
called north, east, south and west. The two directions are from
north to south on track $i$ and west to east on track $j$. Add
an edge from north to east, to be retained as $ij$. Identify each
exit with the next entrance on its track. The first entrance
on track $i$ is $a_i$. Every track has $s-1$ squares.

Inside a square draw $m+1$ horizontal paths from west to east
and $m+1$ vertical paths from north to south. In each direction
use one path for each label of $M$ and one spare path. All
intersections are vertices. On each ordinary edge $e$ of the path
of label $x$ put $x_e$ in a set $F$ to be contracted. The spare
paths carry no contracted pairs. The following change is made at
each meeting of paths with the same label $x$.

Choose a basis $B$ avoiding $x$ and take $y\in B$ on the
fundamental circuit of $x$. Such a choice exists since $x$ is
neither a coloop nor a loop. Then $L=B-\{y\}$ satisfies
$x\notin\cl_M L$. Keep the vertical path
unchanged. Replace the horizontal step $ubv$ through the crossing
$b$ by two paths $ubv,ucv$ as in Figure~\ref{fig:cross}. Put
the $L$-pairs of both edges of $ubv$ and the $y$-pairs of both
edges of $ucv$ into $F$ in place of the two horizontal $x$-pairs.
Denote this local set by $D$. We call $x_{ub},x_{bv}$ a
\emph{marked pair}. In walks on the horizontal path use $ubv$.

\begin{figure}[ht]
\centering
\setlength{\unitlength}{1pt}
\begin{picture}(318,102)
\thinlines
\put(9,52){\vector(1,0){88}}
\put(53,95){\vector(0,-1){86}}
\put(18,57){\makebox(0,0)[lb]{$x$}}
\put(59,85){\makebox(0,0)[l]{$x$}}
\put(125,52){\makebox(0,0){$\longrightarrow$}}
\put(164,52){\vector(1,0){20}}
\put(184,52){\line(2,1){46}}\put(184,52){\line(2,-1){46}}
\put(230,75){\line(2,-1){46}}\put(230,29){\line(2,1){46}}
\put(276,52){\vector(1,0){25}}
\put(230,98){\vector(0,-1){92}}
\put(184,52){\circle*{3}}\put(276,52){\circle*{3}}
\put(230,75){\circle*{3}}\put(230,29){\circle*{3}}
\put(184,63){\makebox(0,0){$u$}}\put(276,63){\makebox(0,0){$v$}}
\put(237,83){\makebox(0,0){$b$}}\put(237,21){\makebox(0,0){$c$}}
\put(207,72){\makebox(0,0){$L$}}\put(253,72){\makebox(0,0){$L$}}
\put(207,31){\makebox(0,0){$y$}}\put(253,31){\makebox(0,0){$y$}}
\put(238,52){\makebox(0,0){$x$}}
\put(169,60){\makebox(0,0){$x$}}\put(294,60){\makebox(0,0){$x$}}
\end{picture}
\caption{Resolving an equal-label crossing. Edge annotations specify
the labels contracted there. The two marked elements have label $x$
on the upper arms and are not contracted.}\label{fig:cross}
\end{figure}

\smallskip\noindent
\emph{Grid model.}
Put $d=2m+3$. Use an array of $s$ by $s$ disjoint blocks of
$(d+1)$ by $(d+1)$ vertices, leaving two extra columns on the
left. Coordinates increase to the right and downwards. In each
used block take local coordinates from $0$ to $d$. The four open
sides, omitting corners, contract to the four boundary vertices.
Include the north-east corner with the east side and keep its
edge to the north side. The horizontal and vertical paths use
coordinates $2,4,\ldots,2m$ in label order, with the spare paths
at $2m+2$. For an equal-label crossing $b$ take $u,v$ one unit
to its left and right and $c$ one unit below. Contract in the graph
the two vertical unit edges from $u,v$ downwards. This gives
Figure~\ref{fig:cross}. These replacements are disjoint.

Between successive blocks join the adjacent east and west sides
at local height $2$, or the south and north sides at local
abscissa $2$, by a single grid edge. A turn on track $i<s$ uses
the otherwise empty diagonal block $(i,i)$, entering on row $2$,
turning at $(2,2)$ and leaving along column $2$. For $i=1$ it
enters directly from $a_1$. Contract each joining edge and each
turn, with its two connecting edges. Contract the leftmost extra
column to $o$. In the next column take $a_i$ at height $2$ of
block row $i$, retain $oa_i$, and contract the edge to the right
of $a_i$ into its first side or turn. Delete all unused edges.
The joining paths meet blocks only at their prescribed sides,
and no two turns use the same block. The only contractions in the
interiors of off-diagonal blocks are the disjoint pairs at $u,v$.

The directed path edges are acyclic. In local coordinates
$(\xi,\eta)$, horizontal first, use the upper vertex of each
contracted pair. Then $2\xi+\eta$ strictly increases on interior
steps, including $uc$ and $cv$. Place entrances first and exits
last. The squares themselves can be processed by increasing row,
then increasing column, because the next square on a track is
always later in this order.

\smallskip\noindent
\emph{Transferring graphic closures.}
Modulo $D$ the two marked elements are parallel. On each upper
arm $x$ and $y$ span one another after contracting $L$, by basis
exchange. The four-cycle $ubvcu$ gives the relation in row $y$.
Also, by the local rank observation at $b$, either marked element
is independent over $D$ and all pairs avoiding $b$. Only the
$L$-labels of $D$ are incident with $b$.

In a closed walk in row $x$, allow marked pairs as consecutive
steps. Suppose that the walk visits the middle vertex of each
such pair just once. An unmarked edge occurring exactly once
is spanned by the other unmarked elements and the local sets
$D$ for the pairs on this walk. Indeed this holds with no
marks by graphic closure. Temporarily unmark one pair and use
induction. Let $p,q$ be its two elements, $e$ the distinguished one and
$T$ the remaining unmarked elements together with the local sets
for the marks on this walk. Induction gives $e\in\cl_P(T\cup\{p,q\})$.
Since $q\in\cl_P(T\cup\{p\})$, this reduces to
$e\in\cl_P(T\cup\{p\})$. All the other steps and the other local
sets avoid $b$, so $p\notin\cl_P(T\cup\{e\})$. Exchange gives
$e\in\cl_P(T)$. It is important here to postpone contracting
pairs outside this walk.

\smallskip\noindent
\emph{The cost of the contractions.}
Consider the part $F'$ of $F$ for a single direction in one square,
including the local modifications if it is horizontal. Let $J$
consist of the last pair on each of its $m$ labelled paths. Over
$F'-J$ the complete fibres on the spare path of the same direction
span $J$. Apply the walk rule to each labelled path and the spare
return path. If the latter has length $\ell$, these fibres have
joint rank at most $\ell r$. After contracting all of $F'$ they
still have rank at least $(\ell-1)r$. Indeed the $\ell-1$ internal
vertices of the spare path avoid every edge used in $F'$. Add the
first $\ell-1$ fibres in order and use the local rank observation
at each new vertex. Write $S$ for the spare fibres and $R=P/(F'-J)$. The inclusion
$J\subseteq\cl_R S$ gives
$r_R(J)=r_R(S)-r_{R/J}(S)\le\ell r-(\ell-1)r=r$.
The last edges lie beyond all modifications. Thus $|J|=m$
in each direction. The sets $F'$ partition $F$ and summing
their rank bounds gives
\[
                    r_P(F)\le |F|-(m-r)s(s-1).
\]

This bound is attained even over $U$, the union of the $s$ whole
fibres at $oa_i$. In each $J$ retain only the last pairs indexed by
a basis. Keep every other pair of $F$. Process all vertices in
the acyclic order described above, starting with the root and
the initial vertices. At each step the incoming labels are
independent. There is at most one at an ordinary step and at
most two at an ordinary crossing. Two present there are distinct,
since spare paths carry no pairs and equal labels trigger the
modification. At $u,b,c,v$ in
Figure~\ref{fig:cross} the incoming sets are
$\{x\},L\cup\{x\},\{x,y\},L\cup\{y\}$, respectively. At each exit
they form a basis. All earlier edges avoid the new vertex. Thus at every step
the selected pairs add their full number to the rank over $U$.
Since $r_P(U)=rs$ by the box ranks, this lower bound and the
upper bound on $r_P(F)$ imply $r_{P/F}(U)=rs$. In particular,
contracting $F$ preserves every rank on $U$ by submodularity.

\smallskip\noindent
\emph{The required minor.}
Retain $U$ and the entire fibres at the north-east edges $ij$.
In any row $x$ all triangle closures hold. To see this, take
a triangle and join the ends of its edges along their respective
tracks, using the paths for $x$. No square is traversed in both
directions. Indeed, in the square of $i<j$ the retained edge is
attached \emph{before} the crossing on track $i$ and \emph{after}
it on track $j$. If the third index is $h$, traversing the crossing
on track $i$ requires $h>j$, while traversing it on track $j$
requires $h<i$. The root counts as index $0$. A square traversed
in both directions would have both its indices in the triangle,
so these cases exhaust the possibilities. The walk rule therefore
applies with any retained edge distinguished.

The $s$ root spokes therefore remain independent in each row. Every spanning
tree spans by triangle closure, so every forest is independent and
each row is graphic. For any $X\subseteq E(M)$ the $X$-part of the
fibre at $ij$ has rank at most $r_M(X)$. Together with the $X$-part
of the spoke at $a_i$ it spans the $X$-part of the spoke at $a_j$.
These spoke parts are skew, each of rank $r_M(X)$, giving the
matching lower bound. The total rank is $rs$ since the spokes
span. The full-rank criterion proves the theorem.
\end{proof}

\begin{corollary}\label{cor:grid}
In \tref{thm:relative} one may use the cycle matroids of any family
of finite simple graphs of unbounded treewidth in place of the
complete graphs. The same holds in both parts of \tref{thm:tests}.
In particular the sequence of square grids suffices.
\end{corollary}

\begin{proof}
A connected matroid of rank at least two has a simple coloopless
simplification. Restrict to it and apply the excluded grid theorem
of Robertson and Seymour \cite{RS}, Lemma~\ref{lem:operations}(a)
and \tref{thm:grid}. The relative theorem gives the required
representation, which restores parallel elements. Conversely all
graphic matroids have incidence representations over the prime
field. For \tref{thm:tests}(ii) also use minor closure of the
square property, proved in Lemma~\ref{lem:symminor}. Inputs of
rank at most one are representable over every field.
\end{proof}

\subsection{Finite certificates for representation implications}

\begin{theorem}\label{thm:imply}
Let $M$ be connected of rank at least two and $\mathcal B$ any
family of finite matroids, possibly empty. The following are equivalent.
\begin{enumerate}
\item[\rm (i)] Every division ring representing $M$ represents
some member of $\mathcal B$.
\item[\rm (ii)] For some $s\ge1$ every member of $\TT(M,G_s)$ has
a minor in $\mathcal B$.
\item[\rm (iii)] For some $k$ every member of $\TT(M,Q_k)$ has
a minor in $\mathcal B$.
\end{enumerate}
When these conditions hold, a finite subfamily suffices.
\end{theorem}

\begin{proof}
Use the class excluding the members of $\mathcal B$ as minors in
\tref{thm:relative} and Corollary~\ref{cor:grid}. The failure of
either (ii) or (iii) is equivalent to the existence of a division
ring representing $M$ and no member of $\mathcal B$, since
representability is minor-closed. At a witnessing size there are
only finitely many labelled products. Choose one minor for each.
If there are no products, the empty family suffices.
\end{proof}

For example, the implication $\Rep(D)\ni M\Rightarrow N\in\Rep(D)$
for all $D$ has a finite certificate consisting of a single graph
size at which every product contains $N$ as a minor. Each product
and minor can be checked by enumerating finite rank tables.
The finite-subfamily assertion also follows from first-order
compactness. The point here is the graph form of the certificate.

\begin{proposition}\label{prop:bound}
Even on simple $3$-connected matroids of rank three, the first
failure size of the unrestricted complete-graph test, when finite,
has no computable upper bound in terms of the number of elements.
The same holds for the grid test. For the corresponding tests with
a symmetric square required, a computable upper bound exists.
\end{proposition}

\begin{proof}
K\"uhne, Pendavingh and Yashfe \cite[Theorem~4.1 and Lemma~4.2]{KPY}
proved undecidability of representability over some division ring.
Their reduction uses finite lists of rank-three matroids. Indeed
all four-sets are dependent, and the frame in their Definition~3.4
has rank three. Simplification preserves representability. A simple
rank-three matroid failing $3$-connectivity is covered by at most two
lines, by the rank definition of a separation. If a side is a coloop,
use a second line through it. Such a matroid is representable over
$\mathbb Q$ by two lines, with their intersection marked exactly
when it belongs to both. Thus the decision problem remains
undecidable on the indicated inputs. A computable bound would decide
it by finite enumeration and \tref{thm:tests}(i) or
Corollary~\ref{cor:grid}. Compare the corresponding argument for
iterated products with $\Delta$ in \cite[Remark~5.14]{BGL}.

For fields, representability is decidable \cite[Section~6.8]{Oxley}.
At each size enumerate the finitely many connected rank tables,
discard the field-representable ones, and search for the first
failure of each remaining table. By \tref{thm:tests}(ii) and
Corollary~\ref{cor:grid} these searches terminate.
\end{proof}

\begin{corollary}\label{cor:nonempty}
Fix the non-Fano matroid $F_7^-$. For simple $3$-connected inputs
$M$ of rank three the question whether, for some $s$, every member
of $\TT(M,G_s)$ has an $F_7^-$-minor is undecidable even under
the promise that products exist for every $s$. The same holds
for grids.
\end{corollary}

\begin{proof}
The non-Fano matroid is representable over a division ring exactly
when its characteristic is different from two. Indeed, normalize a
frame to $e_1,e_2,e_3,(1,1,1)^{\mathsf T}$. The remaining points
are the intersections of opposite sides, giving the three pairwise
sums of unit vectors. Their triple is a basis precisely outside
characteristic two. All other maximal minors of this integer
matrix are zero or units, and its entries are central.

Given a program, enumerate the prime $2$ if it halts and enumerate
nothing otherwise. Apply the effective part of the recent theorem
of Chen, Li and Wang \cite[Theorem~1.1]{CLW}. It gives a simple
connected rank-three matroid admitting a representation in
characteristic zero and over some division ring of each positive
characteristic except the primes enumerated. Its skew characteristic
set is exactly this set. In particular all graph products exist.
By \tref{thm:imply} the required finite size exists precisely when
the program halts. If the matroid is not $3$-connected, it has
a two-line representation over an infinite field of characteristic
two. This is a negative instance and can be replaced by $G_3$.
A computable bound for the first witnessing size on affirmative
instances would therefore decide the halting problem.
\end{proof}

\section{Symmetric powers and the non-Pappus matroid}\label{sec:sym}

For a set $E$, write $\Sym^d(E)$ for the multisets of $d$ elements
of $E$, in monomial notation. Our conventions for symmetric powers follow Mason \cite{Mason} and
Anderson \cite[Definition~2.12]{Anderson}. A symmetric power of degree $d$
of $M$ consists of matroids $Q_i$ on $\Sym^i(E(M))$, $1\le i\le d$,
with $Q_1=M$. Multiplication by any monomial of degree $d-i$ free
of loops identifies $Q_i$ with the corresponding restriction of
$Q_d$. A multiplier divisible by a loop gives a rank-zero restriction.
The full-rank requirement is
\[
                           r(Q_d)=\binom{r(M)+d-1}{d}.
\]
In particular, a \emph{symmetric square} $Q$ has rank
$\binom{r(M)+1}{2}$ and for each nonloop $a$ the labels $ax$ form
a copy of $M$ under $x\mapsto ax$.

For every basis $B$ of $M$, the monomials on $B$ span $Q_d$ by
substitution one position at a time. They are thus a basis by the
rank requirement. Restricting to multiples of a fixed monomial on
$B$ gives the corresponding basis property in lower degrees. Multiplication from one positive
lower degree to another follows by extending both images to degree
$d$ with a common nonloop multiplier, when a nonloop exists. In
particular, when $M$ is loopless of positive rank, existence in
degree $d\ge2$ implies existence in degree two. Over a field one
represents symmetric powers by products of linear forms. The
basis property follows by using basis forms as indeterminates and
the fibre property follows by injectivity of multiplication by a
nonzero form.

\begin{lemma}\label{lem:symminor}
The class of finite matroids admitting a symmetric power of
degree $d$ is minor-closed.
\end{lemma}

\begin{proof}
We give the monomial argument for the minor property \cite{Anderson}.
If all elements are loops, one can take all lower matroids to consist
of loops. Otherwise the multiplication axiom in any lower degree
follows by multiplying through to the top degree by a fixed power
of a nonloop. For a restriction keep the monomials on the
desired subset in every degree. The basis property follows by
extending a basis to one of $M$.

To contract a nonloop $c$, in each degree contract the monomials
divisible by $c$ and retain those avoiding $c$. These contracted
sets are spanned by the corresponding basis monomials on any
basis containing $c$. This gives the required new ranks. It
remains to check multiplication by a single element $a$ in
successive degrees, which suffices by iteration. If $a,c$ are
independent, choose a basis containing both. In degree $i\ge2$
the $a$- and $c$-multiples are spanned by their respective parts
of the monomial basis. Their common basis part consists exactly
of the $ac$-multiples on that basis. After contracting the common
part their remaining basis parts are independent together. Thus on
the $a$-multiples, contracting the $c$-multiples has precisely the
effect of contracting the $ac$-multiples. This is the desired
contraction in the preceding degree under multiplication by $a$.
If $a$ is parallel to $c$, its multiples become loops by the fibre
property. Original loops cause no problem, and contracting a loop
is deletion.
\end{proof}

\subsection{The non-Pappus matroid}

Let $\mR$ be the simple rank-three matroid on $0,\ldots,8$ whose
dependent triples are
\begin{equation}\label{eq:lines}
    012,\quad345,\quad156,\quad246,\quad057,\quad237,\quad048,\quad138.
\end{equation}
Here $ijk$ denotes a triple of points of $\mR$. The two base lines are
$012$ and $345$. The intersections of the cross lines are $6,7,8$,
and these three points are independent. In the symmetric square we
use $ij$ for an unordered pair, allowing $i=j$. We call the set
of all pairs containing $i$ the $i$-row. If $ijk$ is a listed line,
any two of $xi,xj,xk$ span the third, for every $x$.

\pagebreak[3]
\begin{proposition}\label{prop:obstruction}
The non-Pappus matroid has no symmetric square.
\end{proposition}

\begin{proof}
Suppose $Q$ were a symmetric square. Its rank would be six. Two
full rows $i,j$, together with a pair $uv$ neither of whose entries
belongs to the line through $i,j$, span $Q$. Indeed $ui,uj,uv$
span the $u$-row, and the rows at the basis $i,j,u$ span $Q$.

Consider three five-element subsets of $E(Q)$,
\[
\begin{aligned}
 Z  &=\{00,15,24,36,78\},\\
 S  &=\{00,05,15,23,34\},\\
 S' &=\{00,04,24,13,35\}.
\end{aligned}
\]
First $S$ spans $Z$. The left half of the table below gives the
successive steps, each using just one line of \eqref{eq:lines}.
The right half will be used for the opposite bound.
\begin{equation}\label{eq:certificate}
\begin{array}{c@{\quad}c@{\quad}c|c@{\quad}c@{\quad}c}
\multicolumn{3}{c|}{\text{start with }S}&
\multicolumn{3}{c}{\text{start with }Z\cup\{01\}}\\
\text{known}&\text{line}&\text{add}&
\text{known}&\text{line}&\text{add}\\ \hline
05,15&012&25&00,01&012&02\\
00,05&057&07&01,15&057&17\\
23,25&345&24&02,24&048&28\\
23,34&246&36&17,78&138&37\\
24,34&237&47&28,78&237&38\\
07,47&048&78&&&
\end{array}
\end{equation}
The permutation $(1\,2)(4\,5)(7\,8)$ preserves the line list and
$Z$ and takes $S$ to $S'$. Relabelling the six steps therefore
shows that $S'$ also spans $Z$. This uses no symmetry of $Q$.

Together $S,S'$ span the $0$-row by $00,05,04$, then the $1$-row
by $01,15,13$. The pair $34$ has both entries outside $012$.
Thus $S\cup S'$ spans $Q$. Submodularity on the closures gives
\[
     r_Q(Z)\le r_Q(S)+r_Q(S')-r_Q(S\cup S')\le 5+5-6=4.
\]
On the other hand the right half of \eqref{eq:certificate} gives
$36,37,38$ in the span of $Z\cup\{01\}$. These span the $3$-row
because $678$ is independent. In particular we obtain $23$.
Now $02,24,23$ span the $2$-row, and both entries of $00$ are
outside $237$. Hence $Z\cup\{01\}$ spans $Q$, giving $r_Q(Z)\ge5$.
\end{proof}

This obstruction is of minimum possible rank. Every matroid of
rank at most two is representable over an infinite field. In rank
three it is also of minimum size, since every matroid of rank
three on at most eight elements is representable over a field
by Fournier's result, as recorded in
\cite[Proposition~6.4.10 and the following paragraph]{Oxley}.

\subsection{Representations over division rings}

The following classical fact about non-Pappus representations
is recalled in \cite[Section~5]{HK}. We include the coordinates
because we need the assertion over \emph{every} noncommutative
division ring.

\begin{lemma}\label{lem:fixed}
If $g,h$ are noncommuting elements of a division ring $D$, then
$\mR$ has a representation over the division subring generated by
$g,h$.
\end{lemma}

\begin{proof}
Write $a_i=i$, $b_i=i+3$, $c_i=i+6$ for $0\le i\le2$.
Put $(x_0,x_1,x_2)=(0,1,g)$ and $(y_0,y_1,y_2)=(0,1,h)$.
Take columns
\[
  a_i=(x_i,0,1)^{\mathsf T},\qquad
  b_i=(y_i,1,1)^{\mathsf T},\qquad
  c_i=(u_i,1,1+v_i)^{\mathsf T}.
\]
In this chart the line $a_j b_k$ has equation $u=x_jv+y_k$.
For $\{i,j,k\}=\{0,1,2\}$ intersect $a_j b_k$ with $a_k b_j$.
Writing $t=(g-1)^{-1}(h-1)$ gives
\[
      (u_2,v_2)=(1,1),\qquad
      (u_1,v_1)=(h,g^{-1}h),\qquad
      (u_0,v_0)=(h+t,t).
\]
None of the $c_i$ lies on either base line. The three $v_i$ are
distinct, since equality of any two would give $g=h$. An extra
incidence of $c_i$ with $a_i b_i$ would imply, in order $i=0,1,2$,
\[
                   gh=1,\qquad h=g^{-1}h+1,\qquad g+h=1,
\]
each of which forces commutation. Every other unwanted cross-line
incidence would make two distinct base points coincide, by one of
the prescribed incidences. A line through two of the $c_i$ cannot
contain a base point, since one of these $c_i$ already lies on a
prescribed cross line through that point.

It remains to check $678$. In the chart, the two successive
differences of the points are
\[
            (t,t-q),\qquad (h-1,q-1),\qquad q=g^{-1}h.
\]
The right-linear functional $(u,v)\mapsto u-gv$ takes values
$1,g-1$ on these differences. If they were proportional, the
first coordinates would give $h-1=t(g-1)$. As $(g-1)t=h-1$,
this would force $g,h$ to commute. No division by two occurs.
\end{proof}
\subsection{Compatible tensor powers}

We shall use a compatible sequence of tensor powers. Grouping the
coordinates in any way must exhibit a product of the \emph{chosen}
lower powers, with the indicated labels.

\begin{lemma}\label{lem:skew}
For every $d\ge1$ there is a division ring $D_d$ containing $d$
mutually commuting copies of a fixed noncommutative division ring
$D_1$. Permuting the copies is induced by automorphisms of $D_d$.
\end{lemma}

\begin{proof}
Use the monoid $H=\mathbb N^3$ with multiplication
\[
 (a,b,c)(u,v,w)=(a+u,b+v,c+w+bu).
\]
Associativity follows by expanding the last coordinate.
In $H^d$ the lexicographic order is strictly preserved on both
sides. Thus $A_d=\mathbb F_2[H^d]$ is a domain, by taking the
largest term. We give the Ore argument to make the maps between
degrees explicit.

For a positive integer $t$ let $V_t$ be the span of the monomials
with $a,b<t$ and $c<t^2$ in each coordinate. Its dimension is
$t^{4d}$ and $V_t V_u\subseteq V_{t+u}$. If $f,g$ are nonzero in
$V_u$, choose $t$ so large that $(t+u)^{4d}<2t^{4d}$. The linear map
\[
 V_t\oplus V_t\longrightarrow V_{t+u},\qquad
 (p,q)\longmapsto pf-qg
\]
has a nontrivial kernel. Both entries of a nonzero kernel vector
are nonzero. Thus $A_d$ has a division ring $D_d$ of left fractions
by Ore's theorem \cite{Ore}.

The monomials $X,Y$ for $(1,0,0),(0,1,0)$ in one coordinate do not
commute. The third coordinate generator is $(XY)^{-1}YX$ in the
division ring. Inserting zero triples off a set of coordinates
embeds the smaller algebra. This extends uniquely to an embedding
of its fraction division ring, since the nonzero denominators
remain nonzero. The embeddings respect composition. Images from
disjoint coordinate sets commute, also after taking inverses, and
bijections of coordinates induce automorphisms.
\end{proof}

\begin{proof}[Proof of \tref{thm:separate}]
Use $g=X$ and $h=Y$ for the two generators of $D_1$. By
Lemma~\ref{lem:fixed} this gives the same matroid $\mR$ as any two
noncommuting nonzero elements of any division ring. Embed the matrix
of $\mR$ into the $d$ different copies of $D_1$ in $D_d$. The
Kronecker product of these $d$ matrices has the required ranks by
Lemma~\ref{lem:commute}. On a subset of coordinates the smaller
product is obtained by an embedding of the corresponding $D_j$,
which preserves matrix ranks by elimination. A permutation of
coordinates acts by an automorphism of $D_d$ and a permutation of
tensor basis vectors. This proves compatibility and permutation
invariance. Proposition~\ref{prop:obstruction} and the lower-degree
restriction property give~{\rm(iii)}.
\end{proof}

\begin{corollary}\label{cor:field}
For a finite connected matroid $M$, the following are equivalent.
\begin{enumerate}
\item[\rm (i)] $M$ is representable over a field.
\item[\rm (ii)] For each $s$, some $P\in\TT(M,G_s)$ has a symmetric square.
\item[\rm (iii)] For each $s$, some $P\in\TT(M,G_s)$ has no $\mR$-minor.
\end{enumerate}
\end{corollary}

\begin{proof}
A field representation supplies the products and their symmetric
squares. By Lemma~\ref{lem:symminor} and
Proposition~\ref{prop:obstruction}, (ii) implies (iii). If $M$ has
rank at least two, apply \tref{thm:relative} to the class excluding
$\mR$. Lemma~\ref{lem:fixed} forces the resulting division ring to be
commutative. The smaller ranks satisfy (i) directly. This also
completes the proof of \tref{thm:tests}.
\end{proof}

\begin{remark}\label{rem:connected}
For disconnected inputs a product with $G_s$ splits over the
components of $M$. This follows by adding the ranks of the component
boxes in \eqref{eq:box}. Thus nonemptiness alone tests representability
of each component over some division ring. The rings need not have
the same characteristic. A common-ring test for any finite matroid
is obtained by first placing the simplifications of its nontrivial
components in one connected matroid. To join two disjoint components,
choose a point from each and add a new point freely on the line they
span. For a subset of the old direct sum the new point is in its
closure precisely when both chosen points are. In any common
representation the sum of the chosen columns realizes this extension.
Conversely restriction recovers the two components. Repeating the
operation and restoring loops and parallel elements after the test
gives the claimed reduction.
\end{remark}
\subsection{A second rank-three obstruction}

The same row argument also rules out a symmetric square for the
non-Desargues matroid. We include the proof since the failure of
tensor compatibility for this matroid \cite[Corollary~7.15]{BGL}
does not in itself give a symmetric-power obstruction.

\begin{proposition}\label{prop:des}
The non-Desargues matroid has no second symmetric power.
\end{proposition}

\begin{proof}
First consider a complete quadrangle in a rank-three matroid.
Take a basis $x,y,z$ and points $X,Y,Z$ on the lines $yz,xz,xy$,
respectively, with $X,Y,Z$ collinear and the six points distinct.
In any symmetric square each of
\[
                             xX,\ yY,\ zZ
\]
is spanned both by $xy,xz,yz$ and by $xY,xZ,YZ$.
The two triples of generators each have rank three, and their
union has rank at least four, since $xY$ together with $xz$
spans $xx$. Thus the three displayed products have rank at most
two. Any two are independent. For example $xX$ and $yY$ lie on
the lines through $xy,xz$ and $xy,yz$, respectively, and neither
is parallel to $xy$. Consequently any two span the third.

The non-Desargues matroid has points $a_i,b_i,c_i$ for $i=0,1,2$
and a centre $d$. Its three-point lines are $da_ib_i$,
$c_i a_j a_k$ and $c_i b_j b_k$ for $\{i,j,k\}=\{0,1,2\}$.
In particular the $c_i$ are independent. The four pairs
\[
                   a_0 b_1,\ a_0 b_2,\ a_1 b_0,\ a_2 b_0
\]
span $d c_1,d c_2$ by the quadrangle observation, with opposite
products $a_j b_k,a_k b_j,d c_i$. They also span $a_0c_0,b_0c_0$,
hence $d c_0$. Thus they span the entire $d$-row of rank three.
After contracting this row, $a_0b_1,a_0b_2$ are independent by
Lemma~\ref{lem:symminor}, since $b_1,b_2$ are independent modulo
$d$. This would give four pairs rank at least five.
\end{proof}
\section{Rank obstructions and excluded minors}\label{sec:rank}

Anderson \cite[Theorem~2.20]{Anderson} proved that the class admitting
a symmetric power in any fixed degree at least two has infinitely
many excluded minors. We give explicit excluded minors whose
connectivity grows linearly with rank. The proof starts with a
rank identity internal to a single symmetric power.

\subsection{Ranks of products of sets}

A product of sets denotes all products of their labels, with
separate slots before the order is forgotten. Let $f_t(a)$ count
degree-$t$ monomials on $a$ letters. Thus $f_t(a)=\binom{a+t-1}{t}$
for $a>0$, $f_0(0)=1$ and $f_t(0)=0$ for $t>0$. Put $f=f_2$ and
\[
              D_p(a,w)=\sum_{k=0}^{p-1}f_k(a)f_{d-k}(w-a).
\]

For a power represented by products of linear forms the question
is a Hilbert function calculation for products of linear ideals.
Derksen \cite[Theorem~4.1]{Derksen} gives a general formula in that
setting. See also Conca and Tsakiris \cite{CT}. We obtain the
following identity using only substitution in a single slot and
the prescribed total rank. In particular no linear representation
of either matroid is required.

\begin{theorem}[Ranks of products]\label{lem:rectangle}
Let $Q$ be a degree-$d$ symmetric power of $M$, with rank function
$\rho$. Let $X_1,\ldots,X_g\subseteq W$ have ranks $a_1,\ldots,a_g$
and let $w=r(W)$. Suppose $r(X_i\cup X_j)=w$ for $i\ne j$.
For nonnegative $p_i$ with $p=\sum_i p_i\le d$,
\[
     \rho\bigl(X_1^{p_1}\cdots X_g^{p_g} W^{d-p}\bigr)
                       = f_d(w)-\sum_i D_{p_i}(a_i,w).
\]
More generally, for $Y=Y_1\cdots Y_r$ with $Y_j\subseteq W$,
if $X\subseteq W$ satisfies $r(X\cup Y_j)=w$ for every $j$ and
$r+p\le d$, then
\begin{equation}\label{eq:loss}
     \rho(YW^{d-r})-\rho(YX^pW^{d-r-p})=D_p(r(X),w).
\end{equation}
The $Y_j$ need not span in pairs.
\end{theorem}

\begin{proof}
It suffices to prove \eqref{eq:loss} and add the groups in turn.
Put $a=r(X)$ and $S_k=YX^kW^{d-r-k}$ for $0\le k\le p$.
Extend a basis of $X$ to one of $W$. The degree-$d$ monomials on
the latter with at least $p$ letters in the former are a basis of
$L=X^p W^{d-p}$ by substitution. Hence $\rho(L)=f_d(w)-D_p(a,w)$.

The union of $L$ and $S_0$ spans $W^d$. In a free slot substitute
from $X\cup Y_1$. A letter from $X$ reduces the number of remaining
$X$-slots by one. A letter from $Y_1$ lets us remove $Y_1$ from
the list. Repeat, choosing either role in an overlap. Each branch
fills all $p$ slots in $X$ or exhausts the list in at most $d$ steps.
Since $S_p\subseteq L\cap S_0$, submodularity gives
$\rho(S_0)-\rho(S_p)\ge D_p(a,w)$.

For the converse let $C\subseteq W$ satisfy $r(C\cup Y_j)=w$
for every $j$. Write $b=w-r(C)$. For $s\ge1$ and a fixed monomial
$t$ of degree $d-r-s\ge0$, we claim
\begin{equation}\label{eq:increment}
            \rho(tYW^s)-\rho(tYCW^{s-1})\le f_{r+s}(b).
\end{equation}
If $r=0$, extend a basis of $C$ to a basis of $W$. Of the
degree-$s$ basis monomials, only the $f_s(b)$ using the new
letters alone can add rank after multiplication by $t$.
If $b=0$, substitution gives zero on the left.

Otherwise choose $z\in Y_1\setminus\cl_M C$ and set
$C'=C\cup\{z\}$. Induct on $r+b$. The contribution with $C'$ in
place of $C$ is at most $f_{r+s}(b-1)$. It remains to bound the
cost of adjoining $tzYW^{s-1}$ to $tYCW^{s-1}$. Write
$Y'=Y_2\cdots Y_r$. The old set contains $tzY'CW^{s-1}$, since
$z\in Y_1$, and the added set lies in $tzY'W^s$, since
$Y_1\subseteq W$. Submodularity bounds the cost by
\[
            \rho(tzY'W^s)-\rho(tzY'CW^{s-1})\le f_{r+s-1}(b)
\]
by induction with multiplier $tz$. The two bounds sum to
$f_{r+s}(b)$, proving \eqref{eq:increment}.

For $k<p$ expand the $X^k$ in $S_k$ on a basis of $X$.
For each of the resulting $f_k(a)$ possible multipliers $t$,
apply \eqref{eq:increment} with $C=X$ and $s=d-r-k$.
The old set $tYXW^{s-1}$ is contained in $S_{k+1}$.
Thus $\rho(S_k)-\rho(S_{k+1})\le f_k(a)f_{d-k}(w-a)$.
Summing proves \eqref{eq:loss}.
\end{proof}

There is no inequality in a fixed direction if pairwise spanning
is dropped. In the free matroid on $W=\{a,b,c,e\}$ take $d=3$
and three groups of multiplicity one. The product
$\{a\}\{a,b\}\{c,e\}$ has rank four and the formula would give two.
The product $\{a,b\}\{a,c\}\{a,b,e\}$ has rank ten and the
formula would give eleven.

For two sets $X,Y$ take $W=X\cup Y$, $a=r(X)$, $b=r(Y)$ and
$w=r(W)$. In a symmetric square the theorem gives
\begin{equation}\label{eq:rect}
 \rho(XY)=f(w)-f(w-a)-f(w-b)=ab-\binom{a+b-w}{2}.
\end{equation}

\subsection{Three arbitrary sets}

For three prescribed slots the correction for pairs that fail to
span can be computed exactly. Here we use the compatible lower degrees.
For $X_1,X_2,X_3\subseteq W$ put $w=r(W)$, $a_i=r(X_i)$,
$t_{ij}=r(X_i\cup X_j)$, $b_{ij}=w-t_{ij}$ and
\[
             E_{ij}=f_d(b_{ij})-(a_i+a_j-t_{ij})f_{d-1}(b_{ij}).
\]

\begin{proposition}\label{prop:three}
If $X_1\cup X_2\cup X_3$ spans $W$ and $d\ge3$, then
\[
 \rho(X_1 X_2 X_3 W^{d-3})=
 f_d(w)-\sum_i f_d(w-a_i)+\sum_{i<j}E_{ij}.
\]
Thus the seven union ranks determine this rank in every symmetric
power of degree $d$.
\end{proposition}

\begin{proof}
Write $g(S)$ for the rank with one slot from each $X_i$, $i\in S$,
and all remaining slots from $W$. We first prove
\begin{equation}\label{eq:alt}
                  \sum_{S\subseteq\{1,2,3\}}(-1)^{|S|}g(S)=0.
\end{equation}
When the pairs span $W$ this follows from \tref{lem:rectangle}.
Otherwise suppose $X_2\cup X_3$ fails to span $W$. Take
$z\in X_1\setminus\cl_M(X_2\cup X_3)$ and choose a hyperplane $H$
of $M|W$ containing $X_2\cup X_3$ and avoiding $z$. Contract
all multiples of $z$ in degree $d$ and write $\rho'$ for the
resulting rank. For any product $T$ of $r$ of the last two factors,
$n=d-r-1$ and $z\in A\subseteq W$, we have
\begin{equation}\label{eq:pivot}
             \rho(TAW^n)=\rho'(TAW^n)+\rho(zTW^n).
\end{equation}
Indeed $TAW^n$ contains $zTW^n$ and is spanned by it together
with $H^d$, by substitution from $H\cup\{z\}$. The set $H^d$
is skew to all $z$-multiples, since a basis of $H$ together with
$z$ extends to a basis of $M$. Submodularity now gives
\eqref{eq:pivot}. Explicitly, if $D$ is the contracted set, apply
submodularity to $D\cup TAW^n$ and $H^d\cup TAW^n$. Their intersection
contains $TAW^n$ and their union has rank $\rho(D)+\rho(H^d)$.
The reverse bound follows by contracting only $zTW^n$.
The costs in \eqref{eq:pivot} for $A=X_1,W$ cancel. Hence
\eqref{eq:alt} is unchanged on passing to $M/z$ by
Lemma~\ref{lem:symminor}. Induct on $w$.

Finally, $g(\emptyset)=f_d(w)$, $g(i)=f_d(w)-f_d(w-a_i)$ and
\[
            g(ij)=f_d(w)-f_d(w-a_i)-f_d(w-a_j)+E_{ij}.
\]
For the pair formula, $b_{ij}=0$ is \tref{lem:rectangle}.
Otherwise choose $H,z$ as above for this pair, taking
$z\in W\setminus\cl_M(X_i\cup X_j)$. For $d\ge3$, substitution and
skewness split the rank into the degree-$d$ answer with $H$ in
place of $W$ and the degree-$(d-1)$ answer with $W$, the latter
multiplied by $z$. The displayed expression satisfies the same
recursion by Pascal's identity. In degree two it reduces to
\eqref{eq:rect}, independently of $w$. This proves the pair
formula and substitution in \eqref{eq:alt} finishes the proof.
\end{proof}

\subsection{Joining two contractions}

Write $AB$ for the family of pair products in the square.
In subscripts on lower-case ranks, $r_{AB}$ means $r_M(A\cup B)$,
and similarly for longer strings. We say that $C,D$ are skew
over $A$ when
\[
                   r_{AC}+r_{AD}=r_A+r_{ACD}.
\]
This is rank additivity in the contraction by $A$, with contracted
elements treated as loops.

\begin{theorem}\label{thm:split}
Suppose $M$ has a symmetric square. For $A,B,C,D\subseteq W$ put
$n=r(W)$ and suppose $r_{CD}=n$.
\begin{enumerate}
\item[\rm (a)] If $r_{ABC}=r_{ABD}=n$, then
\begin{equation}\label{eq:four}
 f(n-r_{AB})+f(n-r_{AD})+f(n-r_{BD})
       \ \le\ f(r_{AC}-r_A)+f(r_{BC}-r_B).
\end{equation}
\item[\rm (b)] If $C,D$ are skew both over $A$ and over $B$,
then they are skew over $A\cup B$.
\end{enumerate}
\end{theorem}

\begin{proof}
Work on $W^2$ in the square, write $F_X=XW$, and use $+$ for
union in the square. We use the intersections of row sets that
occur in Nakajima's proof for the V\'amos matroid
\cite[Lemmas~3.4--3.6 and Section~3.4]{Nak}.
Here $\rho(F_X)=f(n)-f(n-r_X)$.
For (a) put $H=A\cup B$ and $S=HD+C^2$.
As $F_D+S$ spans and $HD$ is in both sets, \eqref{eq:rect} gives
\[
 \rho(S)\ge f(n)-\rho(F_D)+\rho(HD)=f(n)-f(n-r_{AB}).
\]
The set $F_A+BD$ lies in $F_H\cap F_{A\cup D}$, and the two
row sets together span. Hence
\[
             \rho(F_A+BD)\le f(n)-f(n-r_{AB})-f(n-r_{AD}).
\]
Adding $C^2$ increases this rank by at most $f(r_{AC}-r_A)$.
Indeed this is an upper bound for the gain over $F_A$ alone,
by intersecting $F_A$ and $(A\cup C)^2$ on $A(A\cup C)$ and
using \eqref{eq:rect}. This bounds $\rho(F_A+S)$.
Interchange $A,B$ for the other bound. Since the union of
$F_A+S$ and $F_B+S$ contains $(A\cup B\cup C)^2$, we obtain
\[
                  f(n)+\rho(S)\le\rho(F_A+S)+\rho(F_B+S).
\]
Substitution gives \eqref{eq:four}.

For (b), under the additional spanning assumptions of (a) the
two terms on the right of \eqref{eq:four} cancel the last two
on the left. Hence $r_{AB}=n$. In general, extend a basis of
$A\cup B\cup C$ to one of $W$ by $n-r_{ABC}$ elements of $D$.
Adjoin those elements to $A$. The ranks of $A$, $A\cup B$,
$A\cup C$ and $A\cup B\cup C$ increase by the same amount,
while $r_{AD},r_{ABD}$ are unchanged. Repeat with $C,D$
interchanged. The two skewness hypotheses still hold.
The first case now gives
\[
             r_{AB}+(n-r_{ABC})+(n-r_{ABD})=n,
\]
which proves the assertion.
\end{proof}

The spanning hypothesis on $C,D$ cannot be dropped. In $U_{3,4}$
take the four sets to be singletons. Contracting either $A$ or
$B$ leaves $C,D$ skew, but contracting both makes them parallel.
Part~{\rm(b)} is a conditional case of Ingleton's inequality.
The proof does not assert the unrestricted inequality.

\begin{corollary}\label{lem:vamos}
No sparse paving matroid violating Ingleton's inequality has a
symmetric square. Nor does any of the Lindstr\"om matroids $M(r)$
of \cite{Lind}, $r\ge4$, in the notation of \cite[Section~2]{Anderson}.
\end{corollary}

\begin{proof}
In the sparse paving case Nelson and van der Pol
\cite[Lemma~3.1]{NvdP} give four sets with
$r_A=r_B=r-2$ and $r_{CD}=r$. Each of $A\cup B,A\cup C,A\cup D,
B\cup C,B\cup D$ is a distinct circuit-hyperplane. In the
Lindstr\"om case the four blocks have size and rank $r-2$
and the five indicated unions are distinct hyperplanes,
with $C\cup D$ spanning. In either case the hypotheses of
\tref{thm:split}{\rm(b)} hold but $r_{ABC}=r_{ABD}=r$ and
$r_{AB}=r-1$. This is impossible.
\end{proof}

Anderson's proof of infinitude uses $M(r)\oplus\Delta$.
The corollary applies to $M(r)$ itself. We next give individual
excluded minors and determine their connectivity.

\subsection{An explicit family}

For a partition $(X,Y)$ of a ground set let
$\lambda(X)=r(X)+r(Y)-r(E)$. We use the convention that
$k$-connected means having no separation of order less than $k$.

\begin{theorem}\label{thm:excluded}
For positive integers $i,j,k,l$, put $n=i+j+k+l$ and
$h=\min\{i+l,j+k\}$. There is a rank-$n$ matroid
$V_{i,j,k,l}$ on $2n$ elements with the following properties.
\begin{enumerate}
\item[\rm (i)] It has no symmetric square. Every proper minor is
representable over every infinite field.
\item[\rm (ii)] It is $(h+1)$-connected and has an $(h+1)$-separation.
\item[\rm (iii)] Up to isomorphism the number of matroids in this
family of rank $n$ is
\[
       \frac14\left(\binom{n-1}{3}
          +3\,\ind_{2\mid n}(n/2-1)\right).
\]
\end{enumerate}
In particular, $V_{t,t,t,t}$ is a $(2t+1)$-connected excluded minor
on $8t$ elements for the existence of a symmetric power of any
fixed degree at least two.
\end{theorem}

\begin{proof}
Take four disjoint blocks $A,B,C,D$ of sizes $i+j,k+l,i+k,j+l$,
respectively. For a set $U$ of block names, write $E_U$ for
the union of its blocks. On the four names take the integer
polymatroid $p$ with singleton values the block sizes, $p(\varnothing)=0$,
value $n$ on all triples and the whole set, and pair values
\begin{equation}\label{eq:family}
\begin{array}{c|cccccc}
 U & AB & AC & AD & BC & BD & CD\\ \hline
 p(U)& n-1 & n-l & n-k & n-j & n-i & n.
\end{array}
\end{equation}
At $i=j=k=l=1$ this is the four-block rank function of the V\'amos
matroid. Increasing any parameter by one adds the function taking
value one on sets meeting the corresponding pair $AC,AD,BC,BD$
and zero otherwise. These functions are submodular and nondecreasing.

Take the natural matroid of $p$ \cite{BCF}, with rank
\begin{equation}\label{eq:natural}
              r(X)=\min_U\{p(U)+|X\setminus E_U|\}.
\end{equation}
For completeness, $U=\varnothing$ bounds the rank by cardinality.
For two minimizing index sets take their intersection and union
in the bounds for the intersection and union of the original sets.
Submodularity of $p$ and the two membership indicators of each
element give submodularity of $r$. Monotonicity is immediate.
Moreover $r(E_U)=p(U)$ since
$p(U)\le p(V)+\sum_{a\in U\setminus V}p(\{a\})$.
The table makes $C,D$ skew over $A$ and over $B$ but not over
$A\cup B$. Thus \tref{thm:split} rules out a symmetric square.

\smallskip
\noindent\emph{Proper minors.}
After removing an element $e$ of block $P$, use the smaller blocks
in \eqref{eq:natural}. For deletion and contraction, respectively,
replace $p$ by
\[
\begin{aligned}
 p_{\setminus e}(U)&=\min\{p(U),\,p(U\setminus\{P\})+p(\{P\})-1\},\\
 p_{/e}(U)&=\min\{p(U),\,p(U\cup\{P\})-1\}.
\end{aligned}
\]
For deletion the extra candidate is dominated by the original
candidate indexed by $U\setminus\{P\}$, as at most $p(\{P\})-1$
elements remain in block $P$. For contraction apply
\eqref{eq:natural} to $X\cup\{e\}$ and subtract one. An extra
candidate at $U$ omitting $P$ with the second value is dominated
by the candidate at $U\cup\{P\}$.

A value drops under deletion only at the singleton $P$ and also at
$CD$ if $P=C$ or $D$. Under contraction a value drops exactly
when $P\in U$ or $p(U)=n$. All drops are by one. In particular the
two new tables are their tables at $i=j=k=l=1$ plus exactly the
same rank-one summands as before.

Here are subspaces realizing the four base cases up to interchanging
$A,B$ or $C,D$. We write $12$ for the span of $e_1,e_2$,
$[2+4]$ for the line through $e_2+e_4$, and $1[2+3]$ for the
span of $e_1,e_2+e_3$.
\[
\begin{array}{c|cccc}
 & A&B&C&D\\\hline
 \text{delete in }A &[2+4]&13&12&34\\
 \text{delete in }C &12&13&[2+3+4]&14\\
 \text{contract in }A &1&12&13&1[2+3]\\
 \text{contract in }C &12&13&1&23
\end{array}
\]
In each row the dimension of a sum gives the modified value.
For example in the first row the $13$-plane meets the last two
planes in independent lines. The first line lies in neither sum
of the $13$-plane with one of those planes. In the second row
the three planes contain the same line and the new line is outside
the sum of any two. In the last two rows all pairs of distinct
planes span the three-space. For each rank-one summand add a fresh
coordinate line in just the two specified subspaces.

To realize \eqref{eq:natural} for a table $p'$ given by subspaces
$V_P$, choose vectors one at a time in the assigned subspace.
Avoid each sum of a span of previously chosen vectors and a sum of
the $V_P$ that does not contain the assigned subspace. This is
possible over any infinite field. For a set $X$ of chosen labels
and any $U$, the dimension of the span of their vectors together
with $\sum_{P\in U}V_P$ is
\[
             \min_{T\supseteq U}\{p'(T)+|X\setminus E_T|\}.
\]
Indeed adding a label of block $P$ takes the minimum of the old
dimension plus one and the old dimension computed with $U\cup\{P\}$.
This proves the formula by induction. Take $U=\varnothing$ to
obtain the representation. Further minors preserve it.

\smallskip
\noindent\emph{Connectivity.}
We claim that $\lambda(X)\ge\min\{|X|,|Y|,h\}$ for every partition.
Each set has rank at least the minimum of its size and $h$, by
\eqref{eq:natural}, so we may assume neither side spans.
Take minimizing indices $U,V$ for $X,Y$. Each is empty, a
singleton, or one of the five nonspanning pairs. Put
$\nu(U)=|E_U|-p(U)$. Then
\[
 \lambda(X)\ge p(U)+p(V)+|E\setminus E_{U\cup V}|-n
     = n-\nu(U)-\nu(V)+|E_{U\cap V}|.
\]
The positive deficiencies on $AB,AC,AD,BC,BD$ are $1,i,j,k,l$.
For disjoint index sets their sum is at most $\max(i+l,j+k)$.
For two distinct pairs meeting in a block, its size covers both
deficiencies. For equal pairs the size of the pair covers twice
the deficiency. If one index set has size at most one, the other
deficiency is at most $\max(i+l,j+k)$. This proves the claim.
The cuts $AC\mid BD$ and $AD\mid BC$ have respective values
$j+k$ and $i+l$ and both sides exceed the corresponding value.

\smallskip
\noindent\emph{Counting.}
The five nonspanning pairs of blocks are exactly the nonempty
proper cyclic flats. Indeed each has uniform restriction and
adjoining any outside point increases its rank, by
\eqref{eq:natural}. Conversely a nonspanning circuit violates a
pair constraint and by minimality lies in and spans that pair.
Two distinct pairs jointly span. The incidence vectors on the five
cyclic flats thus recover the four blocks and the missing pair $CD$.
Only row and column interchanges of the matrix with rows
$(i,j),(k,l)$ are possible, and each yields an isomorphism.
Each of the three nonidentity operations fixes $n/2-1$ positive
quadruples for even $n$ and none for odd $n$. Orbit counting proves
(iii). Finally a higher symmetric power would give a square,
whereas a field representation supplies every degree.
\end{proof}

\subsection{Excluding a square while prescribing a minor}

Mayhew, Newman and Whittle \cite[Theorem~1.1]{MNW} proved that
every matroid representable over a given infinite field is a minor
of an excluded minor for that field. We use their operation with
a choice of input that controls all low-order separations.

\begin{theorem}\label{thm:cofinal}
Let $N$ be a rank-$q$ matroid on $m$ elements represented over
an infinite field $K$. Put $g=\min(q+1,\operatorname{girth}(N))$,
with infinite girth for a free matroid. For every
$n\ge\max(4,m+q+3)$ there is a rank-$n$ matroid $Z$ on $3n-4$
elements having $N$ as a minor, with no symmetric square and with
all proper minors representable over $K$. Its girth, cogirth and
connectivity are respectively
\[
          n-1-q+g,\qquad n,\qquad n-1-\max(0,q-g).
\]
\end{theorem}

Thus every field-representable matroid occurs in excluded minors for
every fixed symmetric degree at least two, with connectivity within
a constant of their rank. Take an infinite extension of the field
if necessary. For the empty prescribed minor the construction works
simultaneously over every infinite field and gives connectivity $n-1$.

\begin{proof}
Write $R=n-1$ and $t=R-q$. Append $t$ generic rows to a $q$-row
matrix for $N$ and adjoin the last $t$ unit columns $T$. Pad with
generic columns $W$ in the resulting $R$-space to a total of $2R-2$
columns. Denote the matroid by $J$. For $X\subseteq E(N)$,
$Y\subseteq T$, $V\subseteq W$,
\[
 r_J(X\cup Y\cup V)=
 \min(R,\,|V|+\min(|X|+|Y|,r_N(X)+t)).
\]
Indeed, modulo $Y$ there are $t-|Y|$ new rows on $X$.
Their maximal gain over the old rows is
$\min(t-|Y|,|X|-r_N(X))$. The padding can then increase rank up
to $R$. For each choice of subsets a maximal minor witnessing
this rank is a nonzero polynomial in the new entries. Their finite
product has a nonzero value over the infinite field $K$.

Thus $(J/T)\setminus W=N$. Since $r_N(X)\ge\min(|X|,g-1)$ and
$|Y|\le t$, the formula gives independence for all sets of size
less than $t+g\le R+1$. A shortest circuit of $N$ together with
$T$ is dependent of size $t+g$ when $N$ has a circuit. If $N$
is free, $J$ is uniform and $2R-2\ge R+1$. Hence $J$ has girth
$t+g$ in both cases.

Since $t\ge m+2$, split $E(N)\cup T$ into parts of sizes
$t-1$ and $m+1$. Both sizes are at most $t-1$. Complete each
part with padding columns to size $R-1$.
The resulting sets $A,B$ are independent hyperplanes of $J$.
Indeed adjoining any element from the opposite part gives a basis
by the formula above.

Take two new blocks $C,D$ of sizes $c,n-c$, with $2\le c\le n-2$.
For $X\subseteq ABCD$ write $U=X\cap AB$, $a=|X\cap C|$,
$b=|X\cap D|$, and $\mathcal H=\{AC,AD,BC,BD\}$. The
Mayhew--Newman--Whittle construction has rank function
\begin{equation}\label{eq:mnw}
 r_Z(X)=\min\bigl(n,\ r_J(U)+a+b,\
             \min_{H\in\mathcal H}(n-1+|X\setminus H|)\bigr).
\end{equation}
We verify the formula and the proper minors to make explicit the
effect of dependencies among the old columns.

Embed the space of $J$ as a hyperplane of an $n$-space.
Write $A_0,B_0$ for the spans of $A,B$, and $V_0=A_0\cap B_0$,
of dimension $n-3$. No old column lies in $V_0$. Choose $p$
outside the hyperplane and put $w=p+a_0+b_0$ for any columns
$a_0\in A,b_0\in B$. Place $C,D$ generically in
$S_C=V_0+Kp$, $S_D=V_0+Kw$. For $L=\langle U\rangle$ the
rank obtained is the least of
\[
 \dim L+a+b,\quad \dim(L+S_C)+b,\quad \dim(L+S_D)+a,\quad
 \dim(L+S_C+S_D).
\]
Indeed, adjoining $a$ generic vectors in $S_C$ to a fixed space
$L$ gives dimension $\min(\dim L+a,\dim(L+S_C))$.
Apply this also with $L+S_D$, then adjoin the $b$ vectors in
$S_D$. All these requirements, for all subsets simultaneously,
hold by the same nonzero-polynomial argument.

Let $u$ count the blocks among $A,B$ met by $U$. Modulo $V_0$,
the old columns lie on two independent lines, with neither line
containing the image of $a_0+b_0$. Thus each single-space
dimension is $n-2+u$ and the joint dimension is
$n-1+\ind_{U\ne\varnothing}$. For $u=2$ the two single-space
bounds are redundant. For $u=1$ they cut the rank below $n$
only when $a=0$ or $b=0$, exactly the mixed-union bounds in
\eqref{eq:mnw}. For $u=0$ we have $a,b\le n-2$ and the rank is
$\min(a+b,n-1)$. Thus only $CD$ differs from \eqref{eq:mnw}.
Every proper subset of $CD$ is independent and adjoining any old
point to $CD$ gives rank $n$. Relaxing this circuit-hyperplane
gives $Z$. Deletion in $CD$ and contraction in $AB$ are unchanged,
since the rank queries then avoid the exceptional set.

For deletion of $e\in A$ put
$V'=\langle A-e\rangle\cap B_0$, of dimension $n-4$. Choose
distinct $(n-3)$-spaces $V_C,V_D$ inside $B_0$ containing $V'$
and avoiding every column of $B$. Each such column is outside
$A_0$ and therefore outside $V'$, so it forbids just one direction
in the two-dimensional quotient $B_0/V'$. Use
$V_C+Kp,V_D+Kw$ instead. Modulo either $V_C$ or $V_D$ the
remaining $A$-columns lie on one nonzero direction outside the
image of $B_0$, and the $B$-columns on the one direction in it.
The two single dimensions remain $n-2+u$.
Since $V_C+V_D=B_0$ and $w-p=a_0+b_0\notin B_0$, the joint
dimension is now $n$. This proves the deletion formula.
For contraction of $e\in C$ use the original $R$-space, taking
$C-e$ generic in $V_0$ and $D$ generic in the entire space.
For $a$ of the remaining $C$-labels and $b$ of the $D$-labels
the rank is $\min(n-1,r_J(U)+a+b,n-3+u+b)$.
For $u=0$ the last term is redundant since $a\le n-3$.
For $u=1$ it reduces the cap to $n-2$ exactly when $b=0$.
For $u=2$ the cap stays $n-1$. These are precisely the bounds
of \eqref{eq:mnw} on adjoining $e$ and subtracting one.
The other two cases follow by symmetry. Every proper minor
is a minor of one of these single deletions or contractions.

The five pairs $AB,AC,AD,BC,BD$ have rank $n-1$.
The pair $CD$ and all triples span. Thus $C,D$ are skew over
each of $A,B$, of rank $n-2$, but they are not skew over $AB$.
Part~(b) of \tref{thm:split} excludes a square. The restriction to $AB$ is
$J$, and \eqref{eq:mnw} creates no new circuit smaller than $n$.
Every nonspanning set has size at most $2n-4$. This is clear
inside a member of $\mathcal H$, and otherwise follows from
$r_J(U)+a+b\le n-1$ and $|AB-U|\ge n-1-r_J(U)$.
The hyperplane $AB$ attains the bound, giving cogirth $n$.

Finally let $X,Y$ partition the ground set. If one side spans,
the cut value is the rank of the other side, at least its size
truncated at $t+g-1$. Otherwise put $b(X)=r_J(X\cap AB)+|X\cap CD|$.
Since $b(X)+b(Y)\ge 2n-1$, one side, say $X$, has $b(X)\ge n$.
By \eqref{eq:mnw} it lies inside a mixed union, say $AC$, and has
rank $n-1$. Its complement contains $BD$, of rank $n-1$.
In fact $Y=BD$ since $b(BD)\ge n$ and no other mixed union
contains $BD$. Thus the cut value is $n-2$. This proves connectivity
at least $\min(t+g,n-1)$. Equality follows from the cut $AC,BD$
and the cut separating a shortest circuit from its complement,
as $3n-4\ge 2n$.
\end{proof}

\section{The minimum size of a separation}\label{sec:eight}

The non-Pappus example has the smallest possible rank. For minimum
ground-set size a different pair of matroids is needed. We use the
classification of Mayhew and Royle \cite[Section~6]{MR} in the notation
of Bamiloshin, Ben-Efraim, Farr\`as and Padr\'o
\cite[Section~4]{BBFP}.

\begin{theorem}\label{thm:eight}
A matroid on at most eight elements has a symmetric square if and
only if it is representable over a field. The minimum size of a
matroid with tensor powers in every degree and no symmetric square
is eight. The two such eight-element matroids are $P_3$ and $L'_8$.
\end{theorem}

Of the 44 matroids on at most eight elements with no field
representation, all are rank-four sparse paving matroids on eight
elements. In particular every triple is independent and the dependent
four-sets are circuit-hyperplanes. Of these matroids, 39 violate
Ingleton's inequality, so Corollary~\ref{lem:vamos} rules them out.

\subsection{Two certificates for the remaining five matroids}

The remaining matroids are $P_1,P'_2,P''_2,P_3$ and $L'_8$.
With labels $0,\ldots,7$ their circuit-hyperplanes are as follows
\cite[Section~4.2]{BBFP}. Every member of the $P$ family has the
seven sets in the first line. The additional sets are any subset
of $\{0347,1256\}$, with no additional sets for $P_3$. The second
line is the entire list for $L'_8$.
\begin{equation}\label{eq:smallcircuits}
\begin{array}{c|ccccccc}
 P&0127&0136&0235&0456&1234&1457&2467\\
 L'_8&0127&0156&0246&1236&1357&2347&3456
\end{array}
\end{equation}

In a purported symmetric square, begin with nine pairs. The notation
$i(abc\to d)$ says that $ia,ib,ic$ already obtained span $id$ by
the listed circuit $abcd$. The notation $i(abcd)$ says that these
four entries of row $i$ span the full row since $abcd$ is a basis.
Read each line from left to right and proceed downwards.
\begin{equation}\label{eq:smallproof}
\begin{array}{c|l}
 P&01,\ 04,\ 05,\ 14,\ 15,\ 23,\ 25,\ 34,\ 36\\
  &0(145\to7),\ 1(045\to6),\ 3(246\to7),\ 4(013\to6)\\
  &5(012\to7),\ 6(134\to2),\ 7(035\to2)\\
  &2(3567),\ 4(0123),\ 5(0124),\ 6(1235)\\ \hline
 L'_8&01,\ 02,\ 03,\ 12,\ 14,\ 25,\ 34,\ 35,\ 45\\
  &0(123\to6),\ 1(024\to6),\ 2(015\to6),\ 4(135\to7)\\
  &5(234\to7),\ 6(012\to7),\ 7(456\to3)\\
  &3(0457),\ 1(0234),\ 2(0135),\ 4(1235)
\end{array}
\end{equation}
The full rows obtained have indices $2456$ and $1234$, respectively.
In each case these indices form a basis, so the nine starting pairs
span a matroid of rank ten, which is impossible. This proves the
first assertion of \tref{thm:eight}.

\subsection{Tensor powers at the minimum size}

We next need representations compatible across arbitrarily many
factors. There is an important precedent for $L'_8$.
The eight-point torus $T$ of Hochst\"attler and Kromberg
\cite[Section~5, pp.~10--11]{HK} is exactly $L'_8$.
The images of their points $1,\ldots,8$ in our labelling are
$1,0,4,3,5,6,2,7$. The seven nonbases go to the second row of
\eqref{eq:smallcircuits}, and their exceptional basis $2358$ goes
to $0457$. They already showed representability of this matroid
over every noncommutative division ring. We check the following
specific parameter matrices for later use.

\begin{lemma}\label{lem:eightuniv}
Let $g,h$ be any two noncommuting elements of a division ring
$D$. Put $k=1-h$, $d=g-h$ and $c=1+d$. The matrices
$[I_4\mid A_P]$ and $[I_4\mid A_L]$, with columns numbered from
$0$ to $7$ and
\[
 A_P=\begin{pmatrix}
 0&1&1&1\\
 1&0&1&k\\
 1&g&0&hg\\
 1&kg&h&0
 \end{pmatrix},
 \qquad
 A_L=\begin{pmatrix}
 1&1&0&1\\
 g&c&1&g\\
 h&1&1&1\\
 g&1&1&0
 \end{pmatrix},
\]
represent $P_3$ and $L'_8$, respectively.
\end{lemma}

\begin{proof}
We use the parameter matrices (10) and (11) of
\cite[Section~4.2]{BBFP}, where particular quaternion choices
give the two representations. We verify that each matrix works
for every noncommuting parameter pair.
Write $u,v,w,z$ for the last four columns of either matrix,
and $e_i$ for the identity columns. Each zero entry supplies a
relation on four columns, with every coefficient nonzero. The
remaining relations for $A_P$, with $s=1+g$, are
\[
 v-ug+wg=e_0s,\qquad v-z-ukg=-e_1ks,\qquad
 w-z-uh=-e_2hs.
\]
For $A_L$ they are
\[
\begin{aligned}
 v-w&=e_0+e_1d,& u-wg&=e_0-e_2d,\\
 v-z&=e_1k+e_3,& u-z&=-e_2k+e_3g,\\
 u-v+wk&=e_3d.&&
\end{aligned}
\]
All displayed coefficients are nonzero since $g,h$ do not commute.
These relations give the seven sets in each row of
\eqref{eq:smallcircuits}, with each column spanned by the other
three on its set.

Here is a short finite check of which bases remain to be verified.
For a row $\mathcal L$ of \eqref{eq:smallcircuits} and each four-set
$X\notin\mathcal L$, start with $S=X$ and repeat four times
\[
          S\ \longleftarrow\
          S\cup\bigcup\{L\in\mathcal L:|L\setminus S|=1\}.
\]
For $P_3$ the result is the entire set in 60 cases, and for $L'_8$
in 56 cases. The other sets are unchanged and listed below.
Each enlargement preserves span, so every four-set reaching the
whole set is a basis.

The table gives a combination of the new columns modulo the
identity columns present in the four-set. The result is a multiple
of the indicated unit vector. After this pivot the remaining unit
vectors are obtained by substitution.
\[
\begin{array}{c|c|l|l}
 & X & \text{combination}&\text{residue}\\ \hline
 P_3&0347&z-uk&e_2(hg-k)\\
    &1256&v-w&e_3(kg-h)\\
    &3567&z-v-(w-v)k&e_2(hg-gh)\\ \hline
 L'_8&0134&u&e_2h\\
    &0235&v&e_1c\\
    &0367&z-w&e_1(g-1)\\
    &0457&u-vg+zd&e_1(hg-gh)\\
    &1245&u-v&\multicolumn{1}{l}{e_3(g-1)}\\
    &1467&z+wg-u&e_2c\\
    &2567&z+w-v&e_1h
\end{array}
\]
In the third row, for instance, $e_3$ is already present and $e_2$
is obtained from the table. Now $v$ gives $e_0$ and $w$ gives
$e_1$. In row $0457$, $z$ gives $e_2$ after the pivot and $v$ gives
$e_3$. Neither $hg=k$ nor $kg=h$ is possible since either identity
would put $g$ in the field generated by $h$. The other residues
are visibly nonzero. This determines all bases, hence both rank
functions.
\end{proof}

\begin{proof}[Completion of the proof of \tref{thm:eight}]
Apply Lemma~\ref{lem:eightuniv} to the generators of $D_1$ in
Lemma~\ref{lem:skew}. As in the proof of \tref{thm:separate},
the commuting embeddings furnish compatible tensor powers of
$P_3,L'_8$ in every degree.

All 44 exceptions are connected. A component of rank less than three
would consist of coloops since every triple is independent, and a
coloop would leave seven points of rank three, impossible in these
sparse paving matroids. A connected matroid of rank at least two
with tensor powers in every degree is representable over a division
ring. Indeed, group the factors successively and take a $\Delta$-minor
in each factor except the first. Lemma~\ref{lem:operations}
applied inductively gives an iterated product with $\Delta$ as
a minor. This is the hypothesis of \cite[Theorem~1.1]{BGL}. Among the 44 exceptions
only $P_3,L'_8$ are representable over division rings
\cite[Theorem~4.1 and Proposition~4.6]{BBFP}.
\end{proof}

\subsection{Which forbidden minors detect fields?}

For a minor-closed class $\cC$, consider the test that for each
$s\ge1$ some member of $\TT(M,G_s)$ belongs to $\cC$. Say that
the test \emph{detects fields} if it is equivalent to field
representability on all connected $M$.

\begin{theorem}\label{thm:detect}
The following are equivalent.
\begin{enumerate}
\item[\rm (i)] The test for $\cC$ detects fields.
\item[\rm (ii)] The class contains every field-representable matroid,
and the test fails on $\mR$.
\item[\rm (iii)] For every division ring $D$, one has
$\Rep(D)\subseteq\cC$ if and only if $D$ is commutative.
\end{enumerate}
If $\cC$ is defined by excluding a family $\mathcal B$ as minors,
the criterion is that no member of $\mathcal B$ is representable
over a field and every noncommutative division ring represents
at least one member. Whenever this holds, some finite subfamily
still detects fields.
\end{theorem}

\begin{proof}
Suppose (i) holds. The connected matroid $\mR$ fails the test by
Proposition~\ref{prop:obstruction}, since a field representation
would supply a square. Each connected field-representable matroid
belongs to $\cC$ by taking $s=1$. Every field-representable matroid
is a minor of a connected one over the same field. To see this,
first replace the original list of columns by nonzero columns
$w_i$ using the three-column construction at the end of the proof
of \tref{thm:relative}. In one more dimension take a point $z$
outside their span and include $z+w_i$ for each $i$. The resulting
triangles through $z$ give connectivity. This proves (ii).

If a noncommutative $D$ satisfies $\Rep(D)\subseteq\cC$, then
Lemma~\ref{lem:fixed} and the graphic incidence construction give
products for $\mR$ in $\cC$ at every size. Thus (ii) implies (iii).
Conversely (iii) and \tref{thm:relative} prove (i) in rank at least
two, and field representations give all the required products in
smaller ranks.

The statement for $\mathcal B$ follows by minor closure of $\Rep(D)$.
Apply \tref{thm:imply} to $\mR$ to reduce to a finite subfamily.
\end{proof}

In particular $P_3$ and $L'_8$ each suffice as a single forbidden
minor. They are the only single forbidden minors of minimum size,
by the same eight-element classification.

\section{Minor-closed classes admitting tensor products}\label{sec:classes}

We finish with a classification in which the two factors range
over the same class. The quantifier on the product is existential.

\begin{samepage}
\begin{mainthm}\label{thm:class}
Let $\cC$ be a minor-closed class of finite matroids containing
$\Delta$. The following are equivalent.
\begin{enumerate}
\item[\rm (i)] For every $M,N\in\cC$, some $P\in\TT(M,N)$ belongs
to $\cC$.
\item[\rm (ii)] There is an at most countable division ring $D$
such that $\cC=\Rep(D)$ and there are two unital embeddings
$\alpha,\beta:D\to D$ with
\[
                    \alpha(x)\beta(y)=\beta(y)\alpha(x)
                    \qquad(x,y\in D).
\]
\end{enumerate}
\end{mainthm}
\end{samepage}

The condition allows fields, with both embeddings the identity.
It also allows noncommutative division rings. For example, in the
union of the $D_d$ of Lemma~\ref{lem:skew} under the initial-coordinate
inclusions, send the generators to the even and the odd positions,
respectively. The two images commute and the union represents
$\mR$.

\subsection{One geometry for the class}

\begin{lemma}\label{lem:one}
Under condition~{\rm(i)} of \tref{thm:class} there is a countable
division ring $K$ with $\cC=\Rep(K)$.
\end{lemma}

\begin{proof}
List all simple connected members of $\cC$ of rank at least two
up to isomorphism. Start with $\Delta$. At each stage take a product
in $\cC$ of the current matroid with the next listed member, using
$\Delta$ again if the list runs out. Each factor is a restriction
by choosing a fibre. The product is simple because distinct points
differ in some coordinate, and the two fibres indexed by distinct
points in that coordinate form a direct sum. It is connected by
chains of circuits within fibres, changing one coordinate at a time.

Next witness every pair of subsets of the preceding stage.
For each pair take a product with $\Delta$ in $\cC$ and perform
\eqref{eq:modular}, simplifying while keeping the old points. No
larger graph test is needed here, since the product with $\Delta$
is available again in $\cC$ after every step.
This gives a chain of unbounded rank with exactly the incidence
properties used in the proof of \tref{thm:relative}. It yields
$\Rep(K)\subseteq\cC$ for a countable division ring $K$.
Every listed member is a restriction of this geometry. Taking direct
sums and restoring points, parallel elements and loops shows that
every member of $\cC$ is represented over $K$.
\end{proof}

\subsection{Commutation forced by a represented product}

The field version of the next result is the representation theorem
of Huang, Liang, Wang and Wang \cite[Theorem~1.3]{HLWW}.
Over a division ring the additional issue is to control which
coefficients commute. We give the two-factor argument.

\begin{lemma}\label{lem:lift}
Let $M,N$ be nonempty connected loopless matroids. Any
representation over a division ring $K$ of a member of $\TT(M,N)$,
taken in its span, is equivalent on the given labels to $A\otimes B$.
Here equivalence allows a change of basis and nonzero right column
scalings, and $A,B$ represent $M,N$ over elementwise commuting
division subrings of $K$.
\end{lemma}

\begin{proof}
Fix bases $I,J$ of the factors. Write $v_{ab}$ for a given column
and expand it in each of its two fibres,
\[
        v_{ab}=\sum_{i\in I}v_{ib} A^b_{ia}
              =\sum_{j\in J}v_{aj} B^a_{jb}.
\]
The support of $A^b_{ia}$ is independent of $b$, since it is
nonzero exactly when $a\notin\cl_M(I\setminus\{i\})$. The analogous
assertion holds for $B^a_{jb}$. Expanding once more and comparing
coefficients in the product basis gives
\begin{equation}\label{eq:flat}
                 B^i_{jb} A^b_{ia}=A^j_{ia} B^a_{jb}.
\end{equation}

Join $i\in I$ to $a\notin I$ whenever $A^b_{ia}\ne0$.
The graph on $E(M)$ so obtained is connected. A partition into
components would partition the basis coordinates and split $M$ as
a direct sum. The same holds on $E(N)$. Choose a spanning tree in
each graph. In one fibre $b_0$ rescale the columns to put ones
on the first tree. Indeed, scaling $v_{ab_0}$ by $s_a$ replaces
$A^{b_0}_{ia}$ by $s_i^{-1}A^{b_0}_{ia}s_a$. Starting at any vertex,
each new tree edge specifies just one new multiplier.

Now use the second tree starting at $b_0$. At an edge $jb$,
if the $b$-fibre is already fixed, multiply each $v_{aj}$ by
the current $B^a_{jb}$, making this coefficient one. When the
$j$-fibre is fixed instead, multiply each $v_{ab}$ by its inverse.
None of these coefficients vanish. Equation~\eqref{eq:flat} now
identifies the two horizontal matrices. Proceeding along the tree
gives the same $A$ in every fibre. For arbitrary $j,b$ we have
$B^i_{jb}A_{ia}=A_{ia}B^a_{jb}$. The first tree gives
$B^i_{jb}=B^a_{jb}$ along its edges, hence the common value $B_{jb}$
is independent of $a$. Every $B_{jb}$ commutes with every $A_{ia}$.

Thus the product-basis coefficients are $A_{ia}B_{jb}$.
The division subrings generated by the two sets of entries commute,
since commutation is preserved by sums, products and inversion of
nonzero elements. Restriction to fibres gives the stated
representations. Ranks do not change on extending division rings,
as is seen by row reduction.
\end{proof}

\subsection{Passing from finite configurations to embeddings}

\begin{lemma}\label{lem:diagram}
Let $S$ be a finite subset of a division ring $K$ containing $0,1$.
There is a finite simple connected rank-three matroid $F_S$ over
$K$ with the following property. Any representation of $F_S$ over
a division ring $L$ yields an injection $S\to L$ respecting $0,1$
and every sum and product with both arguments and value in $S$.
\end{lemma}

\begin{proof}
We use the von Staudt method, as in \cite[Section~3]{KPY}, and
give the affine constructions to specify the multiplication order. Write $(x,y)$ for the point with column $(x,y,1)^{\mathsf T}$.
Include the origin, $(1,0),(0,1)$ and the ideal points of the
horizontal and vertical directions. Include the ideal point of the
line through $(1,0),(0,1)$, with column $(-1,1,0)^{\mathsf T}$.
For $a\in S$ mark $X(a)=(a,0)$ and $Y(a)=(0,a)$. A line in the
last ideal direction transfers $X(a)$ to $Y(a)$.

For $a,b\in S$ include $(a,b)$, determined by its two projections.
The line through $(a,b)$ in direction $(-1,1)$ meets the first
axis at $X(a+b)$. For multiplication take the line through the
origin and $(a,1)$ and mark its intersection with $y=b$.
This intersection is $(ab,b)$, because the column direction
$(a,1,0)^{\mathsf T}$ is multiplied on the right by $b$.
Its vertical projection is $X(ab)$. Take the matroid of the finite
point set so obtained, identifying coincidences.

Each axis is a rank-two line with at least three points, and the
axes share the origin. They give a connected spanning restriction. The whole
matroid is therefore connected. In any representation over $L$
the two ideal coordinate points and the origin can be made the
coordinate basis, and diagonal changes put the two unit points at
the stated locations. The indicated incidences now force the same
formulas over $L$. Distinct $X(a)$ remain distinct, and if a
construction coincides with an existing point the same label is
used. Thus all specified operations are preserved.
\end{proof}

\begin{proof}[Proof of \tref{thm:class}]
Condition~{\rm(ii)} implies~{\rm(i)} by applying $\alpha,\beta$ to
the two matrices and using Lemma~\ref{lem:commute}.

For the converse, choose $K$ as in Lemma~\ref{lem:one}. For each
finite $S\subseteq K$ containing $0,1$, a product of $F_S$ with
itself is represented over $K$. Lemmas~\ref{lem:lift}
and~\ref{lem:diagram} give two injections of $S$ into $K$ preserving
the specified operations, with the two images commuting elementwise.

Take an increasing exhaustion of $K$ by such finite sets, and let
$\mathcal U$ be a nonprincipal ultrafilter on the positive integers.
In the ultrapower $K_1=K^{\mathcal U}$ the two sequences of partial
maps give unital embeddings $\alpha_0,\beta_0:K\to K_1$ with commuting
images. Indeed, for each argument take the sequence of its images,
assigning any value before that argument enters the exhaustion.
Every required equality and every inequality of distinct images
then holds eventually.

For completeness, the embeddings can be made self-embeddings
without changing the represented finite matroids. Set $K_0=K$,
$K_{n+1}=K_n^{\mathcal U}$ and use the constant-sequence inclusions.
Inductively set
\[
          \alpha_{n+1}=\alpha_n^{\mathcal U},\qquad
          \beta_{n+1}=\beta_n^{\mathcal U}.
\]
These maps extend the preceding ones since a constant sequence
maps to a constant sequence. The two images commute at each stage,
so the union has two self-embeddings with commuting images.

A division ring and its ultrapower represent the same finite
matroids. One direction uses constant matrices. In the other
direction use coordinates of a representing matrix in the ultrapower.
The finitely many rank assertions hold simultaneously on an
ultrafilter-large set of indices, since finite Gaussian elimination
uses only ring operations, inverses of nonzero elements and zero
tests. Thus some coordinate matrix has the same matroid.
The union of the chain also represents just these matroids because
a finite matrix occurs at one stage. Finally take the division
subring generated from $K$ by repeatedly adjoining both images
and closing under division-ring operations. This ring $D$ is at
most countable, is preserved by the two embeddings and satisfies
$\Rep(D)=\Rep(K)=\cC$.
\end{proof}

\begin{corollary}\label{cor:class}
Under condition~{\rm(i)} of \tref{thm:class}, the class $\cC$ equals
$\Rep(F)$ for a field $F$ if and only if $\mR\notin\cC$. If there
is a uniform bound on the sizes of simple rank-two members, then
$\cC=\Rep(\FF_q)$ for a prime power $q$.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:fixed} to the ring given by
\tref{thm:class}. Conversely, a matroid over a field
has a symmetric square. For the last assertion use the size of a
projective line and Wedderburn's theorem.
\end{proof}
\section{Iterating a square}\label{sec:tower}

An iterated symmetric square remembers the intermediate pairs.
For example $(ab)(cd)$ and $(ac)(bd)$ are different labels in a
square of a square when $a,b,c,d$ are distinct. They would give
the same label in degree four. We use this distinction to extract
two independent copies of the preceding matroid.

\begin{samepage}
\begin{theorem}\label{thm:towers}
Let $M$ have a $\Delta$-minor, and let $\cC$ be minor-closed.
\begin{enumerate}
\item[\rm (a)] There are arbitrarily long sequences in $\cC$
starting at $M$ and taking a symmetric square at each step if and
only if $M\in\Rep(K)\subseteq\cC$ for some field $K$.
\item[\rm (b)] There are tensor powers of $M$ in $\cC$ of arbitrarily
high degree if and only if $M\in\Rep(D)\subseteq\cC$ for some division
ring $D$ admitting two self-embeddings with elementwise commuting
images.
\end{enumerate}
In both cases the ring can be taken at most countable.
\end{theorem}
\end{samepage}

\begin{proof}
The representation conditions suffice. For (a) take products of
linear forms at each step. For (b) use the two embeddings in
Lemma~\ref{lem:commute} to iterate tensor squares, giving powers
of degree $2^j$. Restricting coordinates gives all lower degrees.

\smallskip
\noindent\emph{Symmetric squares.}
There are only finitely many labelled symmetric squares of any
finite matroid. Given arbitrarily long chains, choose a successor
still admitting arbitrarily long continuations and repeat. We
obtain $S_0=M,S_1,\ldots$ in $\cC$, with $S_{n+1}$ a symmetric
square of $S_n$. Every $S_n$ is a restriction of its successor.
Let $\mathcal A$ consist of all minors of the $S_n$.

For each $n$ take a basis $I$ of $S_n$ with distinct $x,y\in I$.
In $S_{n+2}$ keep
\[
       (xx)(xa)\quad\text{and}\quad(yy)(ya)
                   \qquad (a\in E(S_n)).
\]
Each family induces $S_n$ by two successive row restrictions.
Their basis portions are disjoint subsets of the monomial basis
$\Sym^2(\Sym^2(I))$. Thus together they give $S_n\oplus S_n$.
In $S_{n+3}$ the pairs with one label from each of these copies
give a tensor product of $S_n$ with itself. Indeed the fibres are
copies and the product basis is independent.

Any two members of $\mathcal A$ are minors of a common $S_n$.
Taking minors in the two factors by Lemma~\ref{lem:operations}
gives a
product in $\mathcal A$. Moreover every member of $\mathcal A$
has a symmetric square, by Lemma~\ref{lem:symminor}. Thus
$\mR\notin\mathcal A$ and Corollary~\ref{cor:class} gives
$\mathcal A=\Rep(K)$ for a field $K$.

\smallskip
\noindent\emph{Tensor powers.}
Here the input powers need not be coherent. We first recall that in
a tensor product of connected loopless factors their coordinates
can be grouped arbitrarily. The restriction to any group, obtained
by fixing the other coordinates, is independent of the fixed values.
The resulting restrictions are themselves factors of the product
by Lemma~\ref{lem:operations}\textup{(b)}.

Let $H$ be a connected simple matroid of rank at least two having
arbitrarily high powers in $\cC$. Divide the coordinates of a large
power into disjoint pairs, fixing any leftover coordinate. Each pair
defines a labelled tensor square of $H$. There are only finitely
many such squares, so some fixed one occurs in arbitrarily many
pairs within a single power as the available degrees grow.
Grouping these pairs and fixing all other coordinates supplies
arbitrarily high powers of that square in $\cC$. Repeating gives a
sequence $H=H_0,H_1,\ldots$ in which $H_{i+1}\in\TT(H_i,H_i)$.
All terms are connected and simple by the fibre argument in
Lemma~\ref{lem:one}. The class of their minors is closed under
taking some tensor product of any two members, by the same
common-stage argument as above, now using $H_{i+1}$ directly.
It contains $\Delta$, so \tref{thm:class} applies.

For a general $M$, list the components of rank at least two of
its simplification as $M_1,\ldots,M_d$. Here $d\ge1$.
In a large power, divide the coordinates into blocks of length $d$,
fixing any leftovers at nonloops. In every block restrict coordinate
$i$ to $M_i$. The resulting product has connected simple factors.
Group by blocks. Among the finitely many possible labelled block
restrictions, some fixed one $H$ occurs in arbitrarily many blocks
of a common product. As before this gives unbounded powers of
$H$ in $\cC$. The preceding paragraph supplies a ring $D$ as in
(b) with $H\in\Rep(D)\subseteq\cC$. Since $H$ contains each $M_i$
as a restriction, direct sum and restoration of omitted elements
give $M\in\Rep(D)$.
\end{proof}

\begin{proof}[Equivalence of \textup{(i)}, \textup{(ii)} and
\textup{(iii)} in \tref{thm:fan}]
A field supplies both constructions. If $M$ has a $\Delta$-minor,
apply \tref{thm:towers}\textup{(a)} with no restriction on the class,
or part~\textup{(b)} with the minor-closed class admitting symmetric
squares. In the latter case $\mR$ forces the ring to be commutative.
A matroid without a $\Delta$-minor has no circuit of size at least
three, since one could contract all but three elements of such a
circuit. It is therefore representable over every field.
\end{proof}

\begin{corollary}\label{cor:strict}
The inclusions
\[
 \{\text{field-representable}\}
 \ \subsetneq\ \{\text{all tensor powers}\}
 \ \subsetneq\ \{\text{division-ring-representable}\}
\]
between classes of matroids are strict even on connected rank-three matroids.
\end{corollary}

\begin{proof}
The first separation is \tref{thm:separate}. The second inclusion
follows from \tref{thm:towers}\textup{(b)} and the trivial case in
the preceding proof. In the rational Hamilton quaternions take
\[
       S=\{0,1,-1,\mathbf i,\mathbf j,\mathbf i\mathbf j,
                         \mathbf j\mathbf i\}.
\]
The incidence matroid $F_S$ of Lemma~\ref{lem:diagram} is connected
of rank three. Any representing division ring contains elements
$u,v$ with $u^2=v^2=-1$ and $uv\ne vu$. Suppose such a ring had
commuting embeddings $\alpha,\beta$ as in \tref{thm:class}. Then
$\alpha(u)$ and $\beta(u)$ commute and have equal squares. Factoring
their difference of squares gives $\alpha(u)=\pm\beta(u)$.
As $\beta(u)$ commutes with $\alpha(v)$, this contradicts $uv\ne vu$.
Apply \tref{thm:towers}\textup{(b)} again.
\end{proof}
\section{The diamond as a fixed factor}\label{sec:book}

We now complete the proof of \tref{thm:fan}. The first ingredient extracts complete
graphs from symmetric powers of just two triangles. The second
shows how a quotient of a symmetric square forces commutation.

\subsection{A complete graph in every degree}

\begin{lemma}\label{lem:grid}
Suppose $w,u,v$ are independent in $B$ and $\{w,u,x\}$ and
$\{w,v,y\}$ are triangles. Every symmetric power of $B$ in degree
$m\ge1$ has a $G_m$-minor, using only products of these five labels.
The conclusion needs only the single-slot substitution rule and
the prescribed total rank in degree $m$.
\end{lemma}

\begin{proof}
Contract all degree-$m$ monomials on the five labels divisible by
$xy$. In the resulting matroid $R$ mark the triangular array
\[
                  b_{ij}=u^iw^{j-i}v^{m-j}
                  \qquad(0\le i\le j\le m).
\]
An entry is outside the closure of all entries in other rows.
Indeed, further contract all $y$-multiples. Replacing $v$ by $w$
one position at a time, in either direction, identifies $b_{ij}$
up to parallelism with $u^iw^{m-i}$. These latter labels are
independent in the quotient. Extend $w,u,y$ to a basis. All
$y$-multiples are spanned by its basis monomials containing $y$,
which are disjoint from the indicated monomials. This proves row
separation. Contracting the $x$-multiples gives column separation
in the same way.

For $i<j$ the two consecutive entries $b_{ij},b_{i+1,j}$
span $e_{ij}=xu^iw^{j-i-1}v^{m-j}$ and $b_{ij},e_{ij}$ span
$b_{i+1,j}$. For fixed $i$ all $e_{ij}$ span one another in $R$,
by interchanging $w$ and $v$ in the presence of $x$. Hence
\begin{equation}\label{eq:rectclose}
       b_{tk}\in\cl_R\{b_{ij},b_{ik},b_{tj}\}
                \qquad(i<t\le j<k)
\end{equation}
when $t=i+1$. Proceed by induction. For a step from $t$ to $t+1$,
the induction hypothesis and the consecutive case give the desired
closure with $b_{tj}$ added to the spanning set. Row separation
puts $b_{tj}$ outside the closure of the four corners in rows
$i,t+1$. Exchange therefore removes this extra entry.

Contract all $b_{ii}$, and label $b_{ij}$ by the edge $ij$ for
$i<j$. For $i<j<k$, equation~\eqref{eq:rectclose} with $t=j$
shows that $ij,ik$ span $jk$. Before contracting the diagonal,
column separation puts $b_{jk}$ outside the closure of
$b_{ij},b_{jj}$. Exchange gives $b_{ik}$ from the other three
corners. Row separation puts $b_{ik}$ outside the closure of
$b_{jk},b_{jj}$, giving the remaining orientation by exchange.
Thus every two edges of a triangle span the third.
The row $b_{0j}$ is independent by column separation, and adjoining
the remaining diagonal entries preserves independence by row
separation. The star at $0$ therefore has rank $m$ after contraction.
Triangle closure and this independent star give $G_m$.
\end{proof}

\subsection{Collapsing the two copies}

\begin{lemma}\label{lem:collapse}
Let $M$ be nonempty, connected and loopless. If
$A\in\TT(M,\Delta)$ has a symmetric square represented over a
division ring $K$, then $M$ is representable over a commutative
subfield of $K$.
\end{lemma}

\begin{proof}
Write $x_a,y_a,z_a$ for the copies of $a\in E(M)$ over the three
points of $\Delta$. Fix a basis $I$ of $M$. In the square $Q$
the pairs $x_a y_b$ carry a tensor product of $M$ with itself.
Indeed the fibres are copies of $M$ and the $x_i y_j$, $i,j\in I$,
are independent, since $x_I\cup y_I$ is a basis of $A$.

Apply Lemma~\ref{lem:lift} to these pairs, with basis $I$ and
the same tree in each factor. Write $v_{ab}$ for the rescaled
columns in the space of $Q$ and $U,V$ for the two commuting
coefficient matrices. Both have ones on the chosen tree.

Now quotient by the span of all $z_a t$ with $a\in E(M)$ and
$t\in E(A)$. This represents the square of the contraction of
the $z$-fibre, by Lemma~\ref{lem:symminor}. In that contraction the
$x$- and $y$-fibres each retain rank function $M$ and $x_a,y_a$
are parallel. This follows also by contracting the third point of
$\Delta$ in Lemma~\ref{lem:operations}. Hence in the quotient
$v_{aj}$ and $v_{ja}$ are both parallel to the nonloop $x_a x_j$.

Fix $j\in I$ and denote quotient images by bars. Write
$\bar v_{ja}=\bar v_{aj}s_a$ with $s_a\ne0$ and $s_j=1$.
Comparison in the independent family $(\bar v_{ij})_{i\in I}$
gives $U_{ia}s_a=s_i V_{ia}$. On every tree edge $s_a=s_i$,
so all are one. Thus $U=V$, and the common entries commute
and generate a field.
\end{proof}

\subsection{The fixed-factor criterion}

\begin{proof}[Equivalence of \textup{(i)} and \textup{(iv)} in \tref{thm:fan}]
Over a field take the Kronecker product with a reduced incidence
matrix of the diamond. Products of linear forms then give all the
symmetric powers.

Conversely fix $P\in\TT(M,F)$ with symmetric powers in unbounded
degrees. Delete the loops of $M$ and their fibres in $P$,
using Lemma~\ref{lem:symminor}. If $M$ has no $\Delta$-minor,
all its circuits have size at most two and $M$ is field-representable.
Otherwise write the loopless part as a direct sum
$M_1\oplus\cdots\oplus M_d$ of nonempty connected matroids.

\smallskip
\noindent\emph{Selecting the factors.}
Label the triangles of $F$ by $\{x,w,y\}$ and $\{w,t,z\}$. Let
$A$ be the restriction to $E(M)\times\{x,w,y\}$ and $A_i$ its
restriction over $M_i$. Choose $C$ so that $M/C$ has a triangle
on $a,b,c$. Contract $C\times\{t\}$ in $P$. The $t$-fibre was
skew to $A$ by the box ranks, so $A$ is unchanged and still skew
to the contracted $t$-fibre. Retain $A$ and the following two
triangles with common point $(a,t)$,
\begin{equation}\label{eq:book}
\begin{array}{c|cc}
 \text{common point}&\multicolumn{2}{c}{\text{other two points}}\\ \hline
 (a,t)&(a,w)&(a,z)\\
 (a,t)&(b,t)&(c,t).
\end{array}
\end{equation}
The second triangle comes from $M/C$. The first retains all three
closure relations from $F$, and its first two points remain
independent. The five-point restriction $B$ has basis
$\{(a,t),(a,w),(b,t)\}$. A basis of $A$ containing $(a,w)$
together with this basis of $B$ is a basis of the retained
minor $L$. The only common label is $(a,w)$.

\smallskip
\noindent\emph{Separating the degrees.}
The $A_i$ form a direct sum by the box ranks. For arbitrarily
large $m$ take a symmetric power of $L$ in degree $2d+m$.
Keep exactly the products of a degree-two monomial on
each $A_i$ and a degree-$m$ monomial on $B$. The factorization of
a retained label is unique. The factors have prescribed degrees,
and the multiplicities of all labels except $(a,w)$ already show
which factor they belong to. The missing multiplicities of $(a,w)$
are then determined by the degrees.

These labels support a member of $\TT(H,B_m)$, where $B_m$ is
the induced symmetric power of $B$ and $H$ is the restriction in
degree $2d$ to the indicated products from the $A_i$. Indeed the
fibres are the claimed restrictions by the multiplication axiom.
Products of the indicated monomial bases are distinct monomials
on a single basis of $L$, hence independent. This proves the
tensor assertion by the full-rank criterion. In the same way $H$
has, in coordinate $i$, fibres equal to a symmetric square $Q_i$
of $A_i$. Each $A_i$ is connected by its fibres. Each $Q_i$ is
connected because its rows are connected and meet pairwise.
Changing one coordinate at a time now proves connectedness of $H$.

\smallskip
\noindent\emph{Getting one characteristic.}
By Lemma~\ref{lem:grid} and passage of tensor products to minors
of a factor (Lemma~\ref{lem:operations}), $H$ admits a product
with $G_m$. There are only finitely many possible
labelled $H$, so some fixed $H$ works for unbounded $m$. By
\tref{thm:tests}{\rm(i)} a single division ring $K$ represents $H$
and hence its restrictions $Q_i$. Lemma~\ref{lem:collapse} gives
representations of the $M_i$ over commutative subfields of $K$.
These subfields have the same characteristic. To embed them into
one field, take their tensor product over the prime field and
quotient this nonzero commutative algebra by a maximal ideal. The
unital maps from the individual fields are injective. Direct sum
over the common field and restoration of the loops give
a representation of $M$.
\end{proof}

\begin{corollary}\label{cor:tropical}
Let $\mathcal L$ be the class of finite loopless matroids whose
tropical linear spaces are varieties of tropical ideals.
The following are equivalent.
\begin{enumerate}
\item[\rm (i)] Every member of $\mathcal L$ is field-representable.
\item[\rm (ii)] Each member admits some symmetric square in $\mathcal L$.
\item[\rm (iii)] Each member admits some tensor product with the
diamond matroid $F$ in $\mathcal L$.
\end{enumerate}
\end{corollary}

\begin{proof}
By \cite[Theorem~1.4]{Anderson}, membership in $\mathcal L$ is
equivalent to having symmetric powers of all degrees. A field gives
both constructions, and (ii) can be iterated. Apply
\tref{thm:fan}.
\end{proof}
\section{Further questions}\label{sec:questions}

Can a family of graphs of bounded treewidth characterize
representability over division rings in \tref{thm:tests}(i)?
Corollary~\ref{cor:grid} shows that unbounded treewidth suffices.
Can the dependence of the grid side length on $m$ be removed in
\tref{thm:grid}?

The example $\mR$ separates tensor powers from symmetric powers at
every degree $d\ge2$. The proof does not decide the opposite
direction in Anderson's question. Can one bound the least
degree of a missing ordinary symmetric power by a computable
function of the ground-set size whenever some degree is missing?
This concerns powers of the original matroid. A related question
is whether the diamond can be omitted from condition~\textup{(iv)}
of \tref{thm:fan}. This would settle the ordinary-matroid case of
\cite[Remark~3.18]{Anderson}.

\section*{Declaration of generative AI use}

OpenAI Codex (GPT-6, OpenAI) developed arguments throughout this
paper, drafted the text, assisted with literature searches and wrote
the finite checks and Lean proofs. The latter cover Theorems A--E
in finite rank notation, using left scalars via opposite division
rings. The grid layout and prescribed-minor theorem have written
proofs. Section~\ref{sec:eight} relies on the published enumeration,
and no proof uses the finite experiments. Independent human review
is not claimed.

\end{document}